\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,array,enumitem}
\usepackage[hidelinks]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}
\hypersetup{pdftitle={The complexity of deciding stability of planar homogeneous polynomial vector fields},
 pdfauthor={Jun Liu},
 pdfkeywords={homogeneous vector fields, global asymptotic stability, Lyapunov stability, computational complexity, square-root sum, PosSLP, counting hierarchy, threshold circuits}}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}

\newcommand{\HGAS}{\mathrm{HGAS}}
\newcommand{\HLS}{\mathrm{HLS}}
\newcommand{\ALGSUM}{\mathrm{ALGSUM}}
\newcommand{\INTSIGN}{\mathrm{INTSIGN}}
\newcommand{\SSR}{\mathrm{SSR}}
\newcommand{\PosSLP}{\mathrm{PosSLP}}
\newcommand{\PTIME}{\mathsf P}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\PSPACE}{\mathsf{PSPACE}}
\newcommand{\PP}{\mathsf{PP}}
\newcommand{\CH}{\mathsf{CH}}
\newcommand{\TC}{\mathsf{TC}^0}
\newcommand{\AC}{\mathsf{AC}^0}
\newcommand{\ETR}{\exists\R}
\newcommand{\coETR}{\forall\R}
\newcommand{\Alg}{\mathcal A}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Rea}{Re}
\DeclareMathOperator{\Ima}{Im}
\DeclareMathOperator{\lc}{lc}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\sep}{sep}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\rst}{res}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\redm}{\le_{\mathrm m}^{\mathrm p}}
\newcommand{\eqvm}{\equiv_{\mathrm m}^{\mathrm p}}
\newcommand{\conj}[1]{\overline{#1}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{problem}[theorem]{Open problem}

\crefname{problem}{Open problem}{Open problems}
\Crefname{problem}{Open problem}{Open problems}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\setlist[enumerate]{topsep=3pt,itemsep=2pt,leftmargin=2.2em}
\setlist[itemize]{topsep=3pt,itemsep=2pt,leftmargin=1.6em}
\title{The complexity of deciding stability\\of planar homogeneous polynomial vector fields}
\author{Jun Liu}
\date{23 December 2026}

\begin{document}
\maketitle

\begin{abstract}
How hard is it to tell from the equations of motion whether small disturbances of an equilibrium stay small? What if we also require every trajectory to approach the equilibrium? We study these two questions, Lyapunov stability and global asymptotic stability, for planar homogeneous polynomial systems with rational coefficients.

When the degree varies and the input lists all coefficients, polynomial-time conversions in both directions connect each question with the following one: is a given rational linear combination of real algebraic numbers negative? Each number is specified by an integer polynomial and a rational interval isolating one real root. A fourth equivalent problem asks whether a convergent integral of a rational function over the real line is positive. A polynomial-time algorithm for any one of these problems would solve all four and settle the long-standing square-root-sum problem, which arises when comparing the lengths of polygonal paths. In the other direction, each problem reduces to deciding the sign of an integer computed by a short arithmetic program. This places all four in the counting hierarchy.

We can decide in polynomial time whether the origin is a centre, with nearby trajectories forming closed curves around it. At each fixed degree, all three tests admit constant-depth circuits of polynomial size with majority gates, and at odd degree such circuits need majority gates. At even degrees only Lyapunov stability is possible. We also extend the analysis of global asymptotic stability to quasi-homogeneous systems.
\end{abstract}

\section{Two stability questions}\label{sec:intro}

Consider the planar system of differential equations
\begin{equation}\label{eq:system}
 \dot x=f_1(x,y),\qquad \dot y=f_2(x,y).
\end{equation}
The polynomials $f_1,f_2$ have rational coefficients and are
\emph{homogeneous} of the same degree $d\ge1$. Thus every nonzero term
has total degree $d$. The origin is an equilibrium. We are interested in deciding two fundamental properties: 

\begin{itemize}
\item \emph{Lyapunov stability.} Does every solution stay as close to
the origin as we wish for all future time, provided it starts sufficiently close?
\item \emph{Global asymptotic stability.} Is the origin Lyapunov stable,
and does every solution approach it as time tends to infinity, whatever
its initial position?
\end{itemize}

For a nonzero linear system both questions are easy. The signs of the trace
and the determinant decide them, and these need only a few
multiplications of the input numbers, even when the eigenvalues are
irrational. The same holds at every fixed degree: finitely many
polynomial sign tests in the coefficients decide both questions. For
example, the cubic system of \cref{ex:sqrt2}, with a rational parameter
$k$, is globally asymptotically stable exactly when $k>\sqrt{2}$, that
is, when $k>0$ and $k^2>2$.

The situation changes when the degree can vary. For integers
$b,c_1,\dots,c_m$ and positive integers $a_1,\dots,a_m$, \cref{prop:ssr}
constructs a system of degree $2m+1$ whose origin is globally
asymptotically stable exactly when
\[
 b+c_1\sqrt{a_1}+\dots+c_m\sqrt{a_m}<0 .
\]
No polynomial-time algorithm is known for deciding the sign of such a
sum; we return to this problem below. Our results identify exactly
which arithmetic comparisons stability requires.

\subsection{Main results}

We list all polynomial coefficients in binary, including zeros.
For \eqref{eq:system} we give the degree $d$ and $2d+2$ rational
coefficients. An algorithm runs in \emph{polynomial time} if its
running time is bounded by a polynomial in the number of input bits.

\begin{enumerate}[label=\textup{(\Alph*)},itemsep=6pt]
\item\label{res:uniform} \textbf{Four equivalent questions.}
When the degree can vary, the four questions below are equivalent.
In polynomial time we can turn any instance of one question into
a single instance of any other with the same yes or no answer.
\begin{enumerate}[label=\arabic*.,leftmargin=1.6em]
\item Is the origin of \eqref{eq:system} globally asymptotically stable?
\item Is the origin of \eqref{eq:system} Lyapunov stable?
\item Is the integral of a given rational function over the real line
positive? We require integer coefficients, a denominator with no
real roots and convergence at infinity.
\item Is a given sum of real algebraic numbers with rational weights
negative? For rational $b,c_1,\ldots,c_r$, the test is
\begin{equation}\label{eq:algsum-intro}
 E=b+\sum_{j=1}^r c_j\alpha_j<0.
\end{equation}
Each $\alpha_j$ is the unique root of a given integer polynomial
in a given rational interval. For example, $t^2-2$ and $(1,2)$
specify $\sqrt{2}$.
\end{enumerate}

Call the system \emph{rotating} if every nonzero trajectory turns
around the origin. By homogeneity, one turn then multiplies the
distance from the origin by the same factor for every starting point
\cite{Hahn1967,Samardzija1983,Jerbi2016}. We can write down a sum $E$
that is negative, zero or positive exactly when this factor is below,
equal to or above one. Conversely, we can construct
a single rotating system for \emph{every} sum in \eqref{eq:algsum-intro}.
Its nonzero trajectories spiral inwards for $E<0$, close up for
$E=0$ and spiral outwards for $E>0$. When $E=0$ the origin is a
\emph{centre}, surrounded by closed orbits: it is Lyapunov stable but
not globally asymptotically stable.

\item\label{res:hls} \textbf{Centres.}
We can test $E=0$ in polynomial time and hence recognize a centre
even when the degree varies. Whether we can distinguish inward from
outward spirals in polynomial time remains open.

\item\label{res:fixed} \textbf{Fixed degree.}
Both stability tests and centre recognition take polynomial time
at every fixed degree. With polynomially many majority votes and
negations, each test takes a constant number of parallel steps. At odd
degree each test can itself implement a majority vote. At even degree
only Lyapunov stability is possible. It requires a line of equilibria
and its test can still implement a majority vote.

\item\label{res:quasi} \textbf{Different weights.}
Quasi-homogeneous systems allow $x$ and $y$ to scale by different
powers of the same factor. At variable degree, global asymptotic
stability remains equivalent to \eqref{eq:algsum-intro} for each
fixed pair of coprime odd weights. One even weight suffices for a
polynomial-time test.
\end{enumerate}

\subsection{What would a polynomial-time algorithm settle?}

A polynomial-time algorithm for any of the four questions would
solve all four. How can this be when the two stability tests give
different answers at a centre? The conversion can change the system.
It preserves the answer to the question we started with.

\paragraph{Comparing sums of square roots.}
Consider two polygonal paths with vertices at integer coordinates.
Which path is shorter? Each segment has length $\sqrt{u^2+v^2}$ for
integers $u,v$. Subtracting the total lengths gives a special case of
the \emph{signed square-root-sum problem}. In this problem we ask
whether $b+\sum_j c_j\sqrt{a_j}<0$ for integers $b,c_j$ and positive
integers $a_j$. Garey, Graham and Johnson identified the difficulty
of comparing such lengths in 1976 \cite[pp.~10--11]{GareyGrahamJohnson1976}.
Half a century later, no polynomial-time algorithm is known for the
signed problem \cite[Section~1]{EisenbrandHaeberleSinger2023}.

Every signed square-root sum is an instance of \eqref{eq:algsum-intro}.
A polynomial-time algorithm for either stability question would
therefore settle signed square-root sum. Whether we can convert
stability to signed square-root sum in polynomial time remains open.

\paragraph{Comparing sums of algebraic numbers.}
Question~4 is itself a classical computational task. Software for
exact geometric computation decides the sign of an expression built
from integers by arithmetic operations, radicals and roots of
polynomials. It approximates the expression numerically until the
error falls below a \emph{separation bound}, a threshold that no
nonzero value of such an expression can fall below
\cite{Yap1997,BurnikelFleischerMehlhornSchirra2000,LiYap2001,BurnikelFunkeMehlhornSchirraSchmitt2009}.
For a sum of $r$ algebraic numbers, the number of bits in the known
bounds can grow exponentially with $r$, so this method does not run
in polynomial time. Whether polynomially many bits always suffice is
open even for square roots, where the smallest nonzero values have
been studied closely
\cite{QianWang2006,ChengMengSunChen2010,EisenbrandHaeberleSinger2023}.
Related results concern square roots of polynomials and power series
and inputs written in unary
\cite{KayalSaha2012,GaillardJindal2023,BalajiDatta2024}.

Testing whether a sum is exactly zero is easier. Bl\"omer gave
polynomial-time algorithms for sums of radicals \cite{Blomer1991}, and
identity testing has been studied for more general expressions with
radicals \cite{BalajiNosanShirmohammadiWorrell2022}. Linear relations
among roots of polynomials have been studied both structurally
\cite{Smyth1986,Girstmair1999} and algorithmically
\cite{Just1990,FiekerDeGraaf2007,Combot2026}. What we add is the link
with dynamics: deciding the sign of such a sum is exactly as hard as
deciding planar stability.

\paragraph{Testing the sign of a program's output.}
Start with $1$. Each instruction adds, subtracts or multiplies two
previously computed integers. Is the final integer positive?
This is the \emph{positivity problem for straight-line programs}
\cite{ABKM2009}. A short program can produce a very long integer.
Form $2=1+1$ and square the result $n$ times. The output $2^{2^n}$
has $2^n+1$ binary digits. If the last instruction subtracts two
such large numbers, can we determine the sign without writing them out?

We convert either stability question into one such positivity test.
A polynomial-time algorithm for the program problem would therefore
solve both stability questions. The reverse conversion remains open.
For the program problem itself, only conditional evidence of
hardness is known \cite{BurgisserJindal2024,BlaserDorflerJindal2024}.

Both problems occur in game theory. Etessami and Yannakakis
\cite[Section~3]{EtessamiYannakakis2010} reduced the integer-threshold
question $\sum_j\sqrt{a_j}\le k$ and the program problem to a question
about a three-player game with a unique Nash equilibrium. A player
chooses a specified pure strategy at equilibrium with probability
either zero or greater than $3/4$. Which case holds?

\subsection{What was known about stability?}

Arnold asked whether stability of polynomial vector fields is decidable
\cite{Arnold1976}. Blondel and Tsitsiklis survey complexity results
for stability and related questions in systems and control
\cite{BlondelTsitsiklis2000}. In the plane, Korda gave a decision procedure for
both stability questions at arbitrary degree \cite[Part~III]{Korda2026supp}.
If a ray from the origin is invariant, so that a trajectory starting on
the ray stays on it, both tests take polynomial time. Otherwise every
nonzero trajectory rotates. Korda expressed the change over one turn
in terms of an algebraic number and left the cost of the exact
arithmetic open \cite[Remark~21.1]{Korda2026supp}. Our equivalence
identifies precisely the arithmetic problem that remains.

In higher dimensions even decidability can fail. Korda proved Lyapunov
stability undecidable for some fixed dimension and degree
\cite{Korda2026,Korda2026supp}. Shevchenko, Liu and Liu proved global
asymptotic stability undecidable for each fixed odd degree $d\ge3$ in
all sufficiently large fixed dimensions \cite{ShevchenkoLiuLiu2026}.

\paragraph{Guide to the paper.}
\Cref{sec:prelim} states the results formally and outlines the proofs.
\Cref{sec:criterion,sec:algebraic,sec:fixed,sec:uniform,sec:hardness} prove
the classification for global asymptotic stability.
\Cref{sec:quasi,sec:hls} treat different weights and Lyapunov stability.
\Cref{sec:discussion} collects the results and open questions.

\section{Precise statements and proof outline}\label{sec:prelim}

We first specify the inputs and the meaning of equivalence.
We then explain how one turn of a trajectory encodes an arithmetic
comparison. The last part of the section gives the complexity bounds
and the polynomial estimates used in the proofs.

\subsection{Stability and attraction}

Throughout, $f=(f_1,f_2)$ with $f_1,f_2\in\R[x,y]$ homogeneous of degree $d\ge1$, so that $f(\lambda z)=\lambda^d f(z)$ for $\lambda>0$. Since $f$ is locally Lipschitz, every initial state $z_0\in\R^2$ has a unique maximal forward solution $z(t;z_0)$ of \eqref{eq:system}, defined on $[0,t_{\max}(z_0))$ with $t_{\max}(z_0)\in(0,\infty]$.

\begin{definition}[Stability]\label[definition]{def:gas}
The origin of \eqref{eq:system} is \emph{globally asymptotically stable} (GAS) if
\begin{enumerate}
\item (Lyapunov stability) for every $\varepsilon>0$ there is $\delta>0$ such that $\norm{z_0}<\delta$ implies $\norm{z(t;z_0)}<\varepsilon$ for all $t\in[0,t_{\max}(z_0))$;
\item (forward completeness) $t_{\max}(z_0)=\infty$ for every $z_0\in\R^2$;
\item (global attraction) $z(t;z_0)\to0$ as $t\to\infty$ for every $z_0\in\R^2$.
\end{enumerate}
\end{definition}

Lyapunov stability alone does not require the equilibrium to be isolated. A \emph{centre} is an isolated equilibrium with a punctured neighbourhood foliated by periodic orbits surrounding it.

We list forward completeness separately because solutions can escape to infinity in finite time when $d\ge2$. For homogeneous fields, global attraction and local attraction are equivalent by the scaling law $z(t;\lambda z_0)=\lambda z(\lambda^{d-1}t;z_0)$ for $\lambda>0$.

\subsection{The four decision problems and the reductions}

Write $f_j(x,y)=\sum_{k=0}^d a_{j,k}x^{d-k}y^k$ and let $a$ list
the $2d+2$ coefficients in order, first for $f_1$ and then for $f_2$.
All polynomial encodings are dense. We encode each rational number
by a binary numerator and a nonzero binary denominator. We allow
unreduced fractions and leading zeros. At fixed degree we use equal-width
sign-magnitude blocks as in \cref{sec:fixed}. We reject malformed inputs.

\begin{definition}[The four questions in \cref{sec:intro}]\label[definition]{def:problems}
The following sets consist of the inputs for which the answer is yes.
\begin{enumerate}
\item \emph{Global asymptotic stability.} For fixed $d\ge1$,
$\HGAS(2,d)$ consists of the lists $a\in\Q^{2d+2}$ for which the
origin is GAS. With variable degree, $\HGAS_2$ consists of the pairs
$(d,a)$ with $d\ge1$ in binary and $a\in\HGAS(2,d)$. The input length
$L$ satisfies $L\ge 2d+2$.
\item \emph{Lyapunov stability.} The problems $\HLS(2,d)$ and $\HLS_2$
use the same inputs and require just condition~1 of \cref{def:gas}.
\item \emph{Sign of a rational integral.} A pair $(A,D)$ of polynomials
in $\Z[t]$ belongs to $\INTSIGN$ if $D$ has no real root,
$\deg A\le\deg D-2$ and $\int_{\R}A(t)/D(t)\dd t>0$.
The first two conditions ensure convergence. We can check them in
polynomial time.
\item \emph{Sign of an algebraic sum.} The problem $\ALGSUM$ asks
whether \eqref{eq:algsum-intro} holds. For each real root $\alpha_j$,
the input gives an integer polynomial and an open interval with rational endpoints
isolating that root, with neither endpoint a root
(\cref{def:algsum}).
\end{enumerate}
\end{definition}

A \emph{polynomial-time many-one reduction} $X\redm Y$ is a
polynomial-time computable map $g$ with $x\in X$ if and only if $g(x)\in Y$.
Thus an algorithm for $Y$ solves $X$ after one conversion. We write
$X\eqvm Y$ when the reductions work in both directions.
The main equivalence (\cref{thm:exact,thm:hls}) is
\begin{equation}\label{eq:main-equivalence}
 \HGAS_2 \eqvm \HLS_2 \eqvm \INTSIGN \eqvm \ALGSUM .
\end{equation}

We compare these problems with two others.
\begin{itemize}
\item \emph{Signed square-root sum} ($\SSR$) asks whether
$b+\sum_{j=1}^m c_j\sqrt{a_j}<0$ for $b,c_j\in\Z$ and
$a_j\in\Z_{>0}$ \cite{EisenbrandHaeberleSinger2023}.
\item \emph{Positivity of a straight-line program} ($\PosSLP$) asks
whether $v_n>0$ for a list of instructions
$v_i\gets v_j\circ v_k$ with $1\le i\le n$, $0\le j,k<i$,
$\circ\in\{+,-,\times\}$ and $v_0=1$ \cite{ABKM2009}.
\end{itemize}
By \cref{thm:exact},
\begin{equation}\label{eq:arithmetic-bounds}
 \SSR\redm\ALGSUM\redm\PosSLP.
\end{equation}
The first reduction uses $\alpha_j=\sqrt{a_j}$. For the second we
pass through a rational integral. Neither reverse reduction is known.
For square roots alone, the reduction to $\PosSLP$ follows from
Tiwari's algorithm on an algebraic random-access machine
\cite{Tiwari1992} together with \cite{ABKM2009}.

The signed problem includes $\sum_j\sqrt{a_j}<k$ by taking $b=-k$ and
$c_j=1$. For the weak comparison $\sum_j\sqrt{a_j}\le k$, we first
test equality in polynomial time (\cref{lem:zero}). If the two sides
differ, we use the strict comparison. We make no assumption about a
reduction from signed sums to an integer threshold with only positive
summands.

\subsection{How a turn encodes a sum}

\paragraph{From the equations to a sign.}
The scalar product of the position and velocity measures radial motion.
Their determinant measures angular motion. Set
\begin{equation}\label{eq:HK}
\begin{aligned}
 H&=xf_1+yf_2,& K&=xf_2-yf_1,\\
 R(\theta)&=H(\cos\theta,\sin\theta),&
 \Omega(\theta)&=K(\cos\theta,\sin\theta).
\end{aligned}
\end{equation}
In polar coordinates $\dot r=r^dR(\theta)$ and
$\dot\theta=r^{d-1}\Omega(\theta)$. Each zero of $\Omega$ gives an
invariant ray. If there is at least one such ray, GAS holds exactly
when $R$ is negative at every zero. Lyapunov stability allows rays of
equilibria and requires a separate test (\cref{thm:hls}).

When $\Omega$ has no zeros, integrating the change in $\log r$ over
one turn gives
\[
 I=\int_0^{2\pi}\frac{R(\theta)}{\abs{\Omega(\theta)}}\dd\theta .
\]
The radius is multiplied by $e^I$. Thus GAS holds exactly when $I<0$,
and Lyapunov stability holds exactly when $I\le0$.
The substitution $t=\tan\theta$ gives a rational integral
\cite[Proposition~2.2]{Jerbi2016}. Negating the integrand when needed
puts the strict test in the positive-sign convention of $\INTSIGN$.

Korda \cite[Theorem~20.3]{Korda2026supp} expresses $I/\pi$ as a sum
of algebraic numbers using residues. Related criteria appear in
\cite[Theorem~4]{AlgabaFuentesGarcia2012} for homogeneous systems and
in \cite[Theorem~2.3]{GavrilovHeXiao2026} for centres. The degree of a
polynomial defining the full sum can grow exponentially. We represent
the summands separately, using resultants and complex root approximation
to isolate the imaginary parts of the residues (\cref{thm:exact}).

\paragraph{From a sum to the equations.}
For a simple real root $\alpha$ of $p$, integration of $tp'(t)/p(t)$
around a small positively oriented circle enclosing only $\alpha$
gives $2\pi i\alpha$. A rational parametrisation of the circle lets
us encode the root by a real rational integral. Adding the integrands
and constructing a field from the resulting fraction gives a rotating
system with $I$ a positive multiple of $E$. This proves the converse
for GAS. For Lyapunov stability we first handle $E=0$ separately,
since a centre is Lyapunov stable. Combot's algorithm for rational
relations among polynomial roots gives the polynomial-time equality
test \cite{Combot2026}. It also gives the centre test
(\cref{lem:zero,cor:centre}).

\paragraph{Two ways to determine the sign.}
Factoring the denominator into conjugate factors gives a certificate
of polynomial size over the reals (\cref{sec:algebraic}). This leads
to the fixed-degree algorithm. For the reduction to $\PosSLP$,
Hermite reduction removes repeated poles. A Newton iteration in a
quotient algebra then separates the contributions of the upper and
lower half-planes. A separation estimate lets the program decide
the sign exactly (\cref{sec:uniform}). Neither method searches for
a polynomial Lyapunov function. Such functions can require arbitrarily
high degree \cite{AhmadiParrilo2013} and can fail to exist even for
a GAS planar cubic with integer coefficients \cite{LiuFitzsimmons2026}.
An asymptotically stable homogeneous field always has a homogeneous
Lyapunov function \cite{Rosier1992,BacciottiRosier2005}, and a rational
one when the field is polynomial \cite{AhmadiElKhadir2020}. These
existence results do not bound the cost of deciding stability.

\subsection{Complexity bounds}

We write $\PTIME$ for the problems decidable in deterministic polynomial
time and $\PSPACE$ for those decidable with polynomially many bits of
working storage. A problem belongs to $\NP$ if an input is a yes instance
exactly when it has a polynomial-length certificate accepted by a
polynomial-time verifier. All bounds refer to the binary input length. The restriction to the plane is
important even for cubics. When the dimension varies, Ahmadi proved
strong $\NP$-hardness for asymptotic stability of homogeneous cubic
fields \cite{Ahmadi2012,AhmadiParrilo2013}. In particular, a polynomial-time
algorithm in that setting would solve every problem in $\NP$ in
polynomial time.

\paragraph{Fixed degree and parallel computation.}
Think of a circuit as a sequence of layers, with all gates in one
layer operating in parallel. We allow polynomially many gates in total
and a constant number of layers, independent of the input length.
With negations and AND and OR gates that accept any number of inputs,
we obtain the class $\AC$. Allowing majority gates gives the threshold circuit
class $\TC$. A majority gate on a nonempty list of bits accepts if
at least half are one. We use DLOGTIME-uniform families throughout.
This means that a deterministic algorithm can answer local questions
about gate types and wiring in logarithmic time given the input length
and gate addresses \cite{BarringtonImmermanStraubing1990,Vollmer1999}.

A problem $X$ is \emph{complete for $\TC$ under uniform $\AC$ Turing
reductions} if $X$ belongs to $\TC$ and every problem in $\TC$ can
be solved by uniform $\AC$ circuits with extra gates answering queries
to $X$. Each such gate returns the answer in one step.
\Cref{sec:fixed} specifies the reductions.

For each fixed odd degree, GAS, Lyapunov stability and centre recognition
are complete in this sense (\cref{thm:fixedcomplete,thm:hls,cor:fixedcentre}).
At even degree, GAS and centres are impossible. Lyapunov stability
remains complete and implies a line of equilibria (\cref{rem:nonisolated}).
For $a,b\ge0$ and $e>0$ the linear field $(-ax+by,x-ey)$ is
GAS exactly when $ae>b$. The proof encodes a majority vote in this
product comparison, building on \cite{Kaveh2017,Elegia2025}.

The arithmetic we need in $\TC$ includes addition and comparison of
two $n$-bit integers, addition of $n$ integers of $n$ bits and
multiplication of two $n$-bit integers \cite[Chapter~1]{Vollmer1999}.
Constant-depth composition gives the product of a fixed number of
integers. Iterated multiplication of $n$ integers is also in uniform
$\TC$ \cite{HesseAllenderBarrington2002}, which completed a line
of work on circuits for division
\cite{BeameCookHoover1986,ReifTate1992}.

\paragraph{Variable degree and counting.}
The class $\PP$ consists of the questions for which a polynomial-time
randomized algorithm accepts with probability greater than $1/2$
exactly on yes instances. This probability may be arbitrarily close
to $1/2$. A superscript denotes access to an oracle. For instance,
$\PTIME^{\PP}$ allows a deterministic polynomial-time algorithm to
query a problem in $\PP$, using earlier answers in later queries.
The \emph{counting hierarchy} $\CH$ is the union of $\PTIME$, $\PP$,
$\PP^{\PP}$, $\PP^{\PP^{\PP}},\ldots$
\cite{Wagner1986,Toran1991}. One has $\NP\subseteq\PTIME^{\PP}$
and $\CH\subseteq\PSPACE$. In fact $\PTIME^{\PP}$ contains the
whole polynomial hierarchy \cite{Toda1991}.

Allender, B\"urgisser, Kjeldgaard-Pedersen and Miltersen
\cite{ABKM2009} proved
\begin{equation}\label{eq:posslpCH}
 \PosSLP\in\PTIME^{\PP^{\PP^{\PP}}}\subseteq\CH .
\end{equation}
By \eqref{eq:main-equivalence} and \eqref{eq:arithmetic-bounds},
the same bound holds for all four questions. The authors also
showed that $\PTIME^{\PosSLP}$ equals the Boolean part of polynomial
time in the constant-free Blum--Shub--Smale model
\cite[Section~1.1]{ABKM2009}; see \cite{BlumShubSmale1989} for the
model. The same class is obtained when the machine may use real
algebraic constants \cite[Theorem~1.2]{ABKM2009}. In this model the only constants are
$0$ and $1$, and each exact arithmetic operation or comparison costs
one step. On binary inputs, the model decides exactly the same problems
in polynomial time as a Turing machine with a $\PosSLP$ oracle.
The reductions in \eqref{eq:arithmetic-bounds} together require only
one $\PosSLP$ query.

\paragraph{Certificates over the reals.}
The existential theory of the reals asks whether a Boolean combination
of polynomial equations and inequalities with integer coefficients
has a real solution. We write $\ETR$ for the class of problems
polynomial-time many-one reducible to this question and $\coETR$ for
its complement class \cite{SchaeferStefankovic2017}. The
compendium \cite{SchaeferCardinalMiltzow2024} surveys the problems
known to be complete for $\ETR$. One has
$\NP\subseteq\ETR\subseteq\PSPACE$ \cite{Canny1988,Renegar1992}.
By \cref{prop:etr} and \eqref{eq:main-equivalence}, all four problems
belong to $\ETR\cap\coETR$. For recent results on the inclusion
$\ETR\subseteq\CH$, see \cref{rem:upper}.

\paragraph{Quasi-homogeneous systems.}
For the dense encoding of \cref{sec:quasi}, GAS is equivalent to
$\ALGSUM$ under polynomial-time many-one reductions when the weights
and degree vary, and also for each fixed pair of coprime odd weights
when the degree varies. One even weight gives a problem in $\PTIME$.
At fixed weights and degree the problem is in $\TC$
(\cref{thm:quasicomplexity}).

\subsection{Facts about integer polynomials}

For $P=\sum_{j=0}^n p_jt^j\in\C[t]$ with $p_n\ne0$ and roots $\zeta_1,\dots,\zeta_n$, the Mahler measure is $M(P)=\abs{p_n}\prod_j\max(1,\abs{\zeta_j})$, and $\norm P_2=(\sum_j\abs{p_j}^2)^{1/2}$. The \emph{bit size} of $P\in\Z[t]$ is the least nonnegative integer $\tau$ with $\max_j\abs{p_j}\le2^\tau$. If $P$ is separable, $\sep(P)=\min_{i\ne j}\abs{\zeta_i-\zeta_j}$.

\begin{lemma}\label[lemma]{lem:polyfacts}
Let $P\in\Z[t]$ have degree $n\ge1$ and bit size $\tau$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{pf:cauchy} Every root $\zeta$ of $P$ satisfies $\abs\zeta\le1+2^\tau$.
\item\label{pf:landau} $M(P)\le\norm P_2\le\sqrt{n+1}\,2^\tau$.
\item\label{pf:factor} If $G\in\Z[t]$ divides $P$ in $\Q[t]$ and $G$ is primitive, then $M(G)\le M(P)$.
\item\label{pf:mahler} If $P$ is separable and $n\ge2$, then $\sep(P)>\sqrt3\,n^{-(n+2)/2}M(P)^{1-n}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{pf:cauchy} is Cauchy's bound, \ref{pf:landau} is Landau's inequality \cite[Chapter~4]{Mignotte1992}, and \ref{pf:mahler} is Mahler's root separation bound \cite{Mahler1964}, in the form $\sep(P)>\sqrt3\,n^{-(n+2)/2}\abs{\disc P}^{1/2}M(P)^{1-n}$ together with $\abs{\disc P}\ge1$ for a separable integer polynomial. For \ref{pf:factor}, Gauss's lemma gives $P=GQ$ with $Q\in\Z[t]$; the Mahler measure is multiplicative and $M(Q)\ge\abs{\lc Q}\ge1$.
\end{proof}

\section{The polar criterion}\label{sec:criterion}

Every algorithm in this paper starts from one observation. By homogeneity, the direction of motion depends only on the angle $\theta$, and the speed is $r^d$ times a function of $\theta$, where $r$ is the distance from the origin. After a change of time scale, the angle therefore evolves on its own, and the distance follows. Either some ray from the origin is invariant, or every trajectory keeps turning around the origin. In the first case we check the radial motion along each invariant ray. In the second case we measure how much the distance changes in one turn.

This criterion is due to Hahn \cite{Hahn1967}. Jerbi, Kharrat and Sioud state it in \cite[Theorem~2.1]{Jerbi2016}, and Korda gives the form below \cite[Corollary~21.2]{Korda2026supp}. Our proof treats zeros of the angular velocity of every multiplicity, and it shows that no solution escapes to infinity in finite time. The same polar form underlies the classification of the phase portraits of planar homogeneous fields \cite{Argemi1968,CimaLlibre1990,LlibrePerezRodriguez1996} and the blow-up of degenerate singular points \cite[Chapter~3]{DumortierLlibreArtes2006}.

Let $H,K,R,\Omega$ be as in \eqref{eq:HK}, and let
\[
 Z=\{\theta\in\R/2\pi\Z:\Omega(\theta)=0\}
\]
be the set of angular equilibria. If $\Omega\not\equiv0$ then $Z$ is finite, because $\Omega$ is a nonzero trigonometric polynomial of degree at most $d+1$.

\begin{theorem}[Planar homogeneous GAS]\label{thm:criterion}
Let $f_1,f_2\in\R[x,y]$ be homogeneous of degree $d\ge1$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{crit:rays} If $Z\neq\varnothing$, then the origin is GAS if and only if $R(\theta)<0$ for every $\theta\in Z$. This includes the case $\Omega\equiv0$, in which $Z$ is the whole circle, and zeros of $\Omega$ of arbitrary multiplicity.
\item\label{crit:rotation} If $Z=\varnothing$, then the origin is GAS if and only if
\begin{equation}\label{eq:rotationintegral}
 I:=\int_0^{2\pi}\frac{R(\theta)}{\abs{\Omega(\theta)}}\dd\theta<0.
\end{equation}
In particular, $I=0$ is not a GAS case.
\end{enumerate}
\end{theorem}

In case~\ref{crit:rays}, each invariant ray carries the one-dimensional motion $\dot r=R(\theta)r^d$, so the origin must attract along every such ray. Trajectories off the rays drift towards them, and the theorem says that nothing else can go wrong. In case~\ref{crit:rotation}, $I$ is the change in $\log r$ during one turn. A trajectory therefore approaches the origin exactly when this change is negative. When $I=0$, every nonzero trajectory is a closed orbit.

\subsection{Polar coordinates and a uniform estimate}

For $z\ne0$ write $z=r(\cos\theta,\sin\theta)$. Differentiating $r^2=x^2+y^2$ and $\theta=\arg(x+iy)$ along \eqref{eq:system} and using homogeneity gives
\begin{equation}\label{eq:polar}
 \dot r=r^dR(\theta),\qquad\dot\theta=r^{d-1}\Omega(\theta).
\end{equation}
Introduce the angular time $\tau$ by $\dd\tau/\dd t=r^{d-1}$. In this variable, for as long as the solution exists,
\begin{equation}\label{eq:angulartime}
 \theta'=\Omega(\theta),\qquad r'=rR(\theta),\qquad r(\tau)=r_0\exp\Bigl(\int_0^\tau R(\theta(s))\dd s\Bigr),
\end{equation}
where primes denote $\dd/\dd\tau$. The angular equation on the circle has a unique solution for all $\tau\ge0$. The radial formula then defines a positive $r(\tau)$ for all $\tau\ge0$. Conversely, given the solution of \eqref{eq:angulartime}, the physical time
\begin{equation}\label{eq:physicaltime}
 t(\tau)=\int_0^\tau r(s)^{1-d}\dd s
\end{equation}
is strictly increasing. Its inverse gives the solution $z(t)$ of \eqref{eq:system} in polar coordinates on $[0,t_\infty)$, where $t_\infty=\lim_{\tau\to\infty}t(\tau)$. If $t_\infty<\infty$, the radius must be unbounded, since a bound $r\le M'$ would imply $t(\tau)\ge (M')^{1-d}\tau$ by \eqref{eq:physicaltime}. Thus the solution cannot extend beyond a finite $t_\infty$, and $t_{\max}(z_0)=t_\infty$ in either case.

\begin{lemma}[Uniform estimate]\label[lemma]{lem:uniform}
Suppose there are constants $C\ge0$ and $c>0$, independent of the initial state, such that every solution of \eqref{eq:angulartime} satisfies
\begin{equation}\label{eq:uniform}
 \int_0^\tau R(\theta(s))\dd s\le C-c\tau\qquad(\tau\ge0).
\end{equation}
Then the origin of \eqref{eq:system} is GAS.
\end{lemma}

\begin{proof}
By \eqref{eq:angulartime} and \eqref{eq:uniform}, $r(\tau)\le e^Cr_0e^{-c\tau}$ for all $\tau\ge0$. Since $d\ge1$ and $r(s)\le e^Cr_0$, \eqref{eq:physicaltime} gives $t(\tau)\ge(e^Cr_0)^{1-d}\tau\to\infty$. Hence $t_{\max}(z_0)=\infty$, which is forward completeness. As $t\to\infty$ we have $\tau\to\infty$ and therefore $r\to0$, which is global attraction. Finally $r(t)\le e^Cr_0$ for all $t\ge0$, so $\delta=e^{-C}\varepsilon$ witnesses Lyapunov stability.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:criterion}\ref{crit:rays}}{the invariant-ray criterion}}

\begin{proof}[Proof of necessity]
Let $\theta_*\in Z$. The ray $\{r(\cos\theta_*,\sin\theta_*):r>0\}$ is invariant, since $\dot\theta=0$ on it, and the motion on it obeys $\dot r=R(\theta_*)r^d$. If $R(\theta_*)=0$ the ray consists of equilibria. If $R(\theta_*)>0$ then $r$ is increasing. In both cases solutions on the ray do not converge to the origin, so GAS fails.
\end{proof}

\begin{proof}[Proof of sufficiency]
Suppose $R<0$ on $Z$. If $\Omega\equiv0$, then $Z$ is the whole circle, $c:=-\max R>0$ by compactness, and \eqref{eq:uniform} holds with $C=0$. Hence \cref{lem:uniform} applies.

Otherwise $Z$ is finite and nonempty. By continuity and compactness there are an open neighbourhood $U$ of $Z$ with nonempty complement and a constant $c>0$ such that $R\le-c$ on $U$. Set
\[
 b=\min_{\theta\notin U}\abs{\Omega(\theta)}>0,\qquad M=\max_\theta\abs{R(\theta)}.
\]
Consider a solution of $\theta'=\Omega(\theta)$. Either it is constant, or $\theta(\tau)$ moves monotonically inside one component of the circle minus $Z$, because solutions of an autonomous scalar equation cannot cross equilibria. In the second case the total angular travel is at most $2\pi$, and while $\theta\notin U$ the speed is at least $b$, so the total time spent outside $U$ is at most $2\pi/b$. On the time spent inside $U$ the integrand is at most $-c$, and outside $U$ it is at most $M$. Therefore
\[
 \int_0^\tau R(\theta(s))\dd s\le-c\tau+(M+c)\frac{2\pi}{b}\qquad(\tau\ge0),
\]
for every initial angle. \Cref{lem:uniform} with $C=(M+c)2\pi/b$ proves GAS. No assumption on the multiplicity of the zeros of $\Omega$ was used.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:criterion}\ref{crit:rotation}}{the rotation criterion}}

\begin{proof}
Since $Z=\varnothing$, the continuous function $\Omega$ has constant sign on the circle, and every solution of $\theta'=\Omega(\theta)$ is monotone and makes complete turns. The angular time for one turn,
\[
 T=\int_0^{2\pi}\frac{\dd\theta}{\abs{\Omega(\theta)}},
\]
does not depend on the initial angle, and by the substitution $\dd\theta=\Omega(\theta)\dd\tau$ the change of $\log r$ over one turn is $\int_0^{2\pi}R/\abs\Omega\dd\theta=I$, again independently of the initial angle. Hence
\begin{equation}\label{eq:multiplier}
 r(kT)=r_0e^{kI}\qquad(k=0,1,2,\dots).
\end{equation}

\emph{Necessity.} Suppose $I\ge0$ and fix $z_0\ne0$. By \eqref{eq:multiplier}, $r(kT)\ge r_0$ for all $k$. Let $t_\infty=t_{\max}(z_0)$. If $t_\infty=\infty$, then $t(kT)\to\infty$ and $\norm{z(t(kT))}=r(kT)\ge r_0$, so the solution does not converge to the origin. If $t_\infty<\infty$, forward completeness fails. In both cases GAS fails.

\emph{Sufficiency.} Suppose $I<0$. Write $\tau=kT+s$ with $k\in\N$ and $0\le s<T$, and let $M=\max\abs R$. Then
\[
 \int_0^\tau R(\theta(v))\dd v\le kI+MT\le\frac{I}{T}\tau+\abs I+MT,
\]
because $kI=(I/T)\tau-(I/T)s$ and $-(I/T)s\le\abs I$. \Cref{lem:uniform} applies with $c=-I/T$ and $C=\abs I+MT$.
\end{proof}

\begin{corollary}[Even degree]\label[corollary]{cor:even}
If $d$ is even, the origin of \eqref{eq:system} is not GAS.
\end{corollary}

\begin{proof}
For even $d$ the forms $H$ and $K$ have odd degree $d+1$, so $R(\theta+\pi)=-R(\theta)$ and $\Omega(\theta+\pi)=-\Omega(\theta)$. By continuity $\Omega$ vanishes somewhere, so $Z\ne\varnothing$, and $Z$ is invariant under $\theta\mapsto\theta+\pi$. For $\theta_*\in Z$ the values $R(\theta_*)$ and $R(\theta_*+\pi)$ are opposite and cannot both be negative. \Cref{thm:criterion}\ref{crit:rays} concludes.
\end{proof}

The corollary is in Hahn \cite[Section~17]{Hahn1967}. For odd $d$ the functions $R$ and $\Omega$ are $\pi$-periodic, which we use in the next section.

\section{The rotation integral as an algebraic sign condition}\label{sec:algebraic}

\Cref{thm:criterion} leaves two kinds of test. When there are invariant rays, we evaluate integer polynomials at their finitely many directions; \cref{lem:preprocessing} does this in polynomial time. This section treats the rotating case $Z=\varnothing$, where everything depends on the sign of the rotation integral $I$.

The plan has three steps. The substitution $t=\tan\theta$ turns $I$ into the integral of a rational function over the real line. The residue theorem evaluates that integral, so $I/\pi$ is a real algebraic number. Korda obtained this formula and the algebraicity \cite[Theorem~20.3]{Korda2026supp}. Finally, we split the denominator into the factors with roots in the upper and lower half-planes. This splitting certifies the sign of $I$ by polynomial equations and inequalities. At fixed degree it shows that the GAS coefficient vectors form a set defined by finitely many polynomial inequalities, which \cref{sec:fixed} turns into an algorithm. We also bound the algebraic degree of $I/\pi$ for rational input.

\subsection{Tangent substitution}

Let $d$ be odd and let $f_1,f_2$ have real coefficients. Following \cite[Eq.~(20.2)]{Korda2026supp}, set
\begin{equation}\label{eq:AB}
 A(t)=H(1,t)=f_1(1,t)+tf_2(1,t),\qquad B(t)=K(1,t)=f_2(1,t)-tf_1(1,t),
\end{equation}
and
\begin{equation}\label{eq:D}
 \sigma=\sgn B(0),\qquad D(t)=(1+t^2)B(t),\qquad m=\frac{d+3}{2}.
\end{equation}

\begin{lemma}[Tangent substitution]\label[lemma]{lem:tangent}
Assume $d$ odd and $Z=\varnothing$. Then $B(0)\ne0$, $\deg B=d+1$, $\deg D=2m$, $\deg A\le2m-2$, $D$ has no real roots, and
\begin{equation}\label{eq:realintegral}
 I=2\sigma\int_{-\infty}^{\infty}\frac{A(t)}{D(t)}\dd t .
\end{equation}
\end{lemma}

\begin{proof}
Since $Z=\varnothing$, $K$ does not vanish on the unit circle. In particular $B(0)=K(1,0)\ne0$, and $K(0,1)=-f_1(0,1)\ne0$. The coefficient of $t^{d+1}$ in $B(t)=K(1,t)$ is $K(0,1)$, so $\deg B=d+1$, and $\deg D=d+3=2m$. The degree of $A(t)=H(1,t)$ is at most $d+1=2m-2$. A real root $t_0$ of $B$ would give the zero $(1,t_0)/\sqrt{1+t_0^2}$ of $K$ on the circle, so $B$ and hence $D$ have no real roots.

For odd $d$ the forms $H$ and $K$ have even degree $d+1$, so $R$ and $\Omega$ are $\pi$-periodic and $I=2\int_{-\pi/2}^{\pi/2}R/\abs\Omega\dd\theta$. On $(-\pi/2,\pi/2)$ put $t=\tan\theta$. Homogeneity gives $R(\theta)=\cos^{d+1}\theta\,A(t)$ and $\Omega(\theta)=\cos^{d+1}\theta\,B(t)$, so $R/\Omega=A/B$. Moreover $\abs\Omega=\sigma\Omega$ because $\Omega$ has constant sign and $\Omega(0)=B(0)$. With $\dd\theta=\dd t/(1+t^2)$ this gives \eqref{eq:realintegral}.
\end{proof}

\subsection{Residue formula}

Write $\Res_\zeta h$ for the residue of a rational function $h$ at $\zeta$, with value zero if $h$ is regular there.

\begin{lemma}[Residue formula]\label[lemma]{lem:residue}
Let $A,D\in\R[t]$ with $\deg D=2m$, $\deg A\le2m-2$, and $D$ without real roots. Define
\begin{equation}\label{eq:S}
 S(A,D)=\sum_{\substack{D(\zeta)=0\\ \Ima\zeta>0}}\Res_\zeta\frac{A}{D},
\end{equation}
the sum running over the distinct roots of $D$ in the open upper half-plane. Then $S(A,D)$ is purely imaginary and
\begin{equation}\label{eq:residueformula}
 \int_{-\infty}^{\infty}\frac{A(t)}{D(t)}\dd t=2\pi i\,S(A,D)=-2\pi\Ima S(A,D).
\end{equation}
If $A,D\in\Q[t]$, then $i\,S(A,D)$ is a real algebraic number of degree at most $\binom{2m}{m}$. For the polynomials of \eqref{eq:AB}--\eqref{eq:D} with $Z=\varnothing$,
\begin{equation}\label{eq:Ialgebraic}
 I=-4\pi\sigma\Ima S(A,D),\qquad\text{so}\qquad I<0\iff\sigma\Ima S(A,D)>0 .
\end{equation}
\end{lemma}

\begin{proof}
Since $\deg A\le\deg D-2$, $A/D=O(\abs t^{-2})$ as $\abs t\to\infty$, and $A/D$ has no real poles. Integrating over the segment $[-\rho,\rho]$ closed by the upper semicircle of radius $\rho$ and letting $\rho\to\infty$ gives the first equality in \eqref{eq:residueformula} by the residue theorem. The integral is real, so $S(A,D)$ is purely imaginary, and $2\pi iS=-2\pi\Ima S$. Equation \eqref{eq:Ialgebraic} follows from \eqref{eq:realintegral}.

Suppose now that $A,D\in\Q[t]$. Let $F$ be the splitting field of $(t^2+1)D(t)$ over $\Q$, so $i\in F$. Let $\zeta_1,\dots,\zeta_r$ be the distinct roots of $D$, with multiplicities $\mu_1,\dots,\mu_r$. The partial fraction decomposition
\[
 \frac{A}{D}=\sum_{j=1}^r\sum_{k=1}^{\mu_j}\frac{c_{j,k}}{(t-\zeta_j)^k},\qquad c_{j,k}\in F,
\]
is unique, and $\Res_{\zeta_j}(A/D)=c_{j,1}$. Comparing the coefficients of $1/t$ at infinity gives $\sum_j c_{j,1}=0$. Each $\varsigma\in\mathrm{Gal}(F/\Q)$ permutes the residues as it permutes the roots, by uniqueness of the decomposition. Since the roots occur in conjugate pairs, exactly $r/2$ lie in the upper half-plane. Thus $\varsigma(S(A,D))=\sum_{j\in T}c_{j,1}$ for some $T\subseteq\{1,\ldots,r\}$ of size $r/2$. If $\varsigma(i)=-i$, replacing $T$ by its complement absorbs the minus sign. Hence every conjugate of $iS(A,D)$ is $i$ times such a subset sum, giving the degree bound $\binom{r}{r/2}\le\binom{2m}{m}$.
\end{proof}

\begin{remark}
For rational input the argument uses integration over the entire real line, the absence of real poles and the decay $O(t^{-2})$. All three conditions hold here by \cref{lem:tangent}.
\end{remark}

\subsection{A factorisation certificate}

The residue sum is a coefficient in a partial fraction decomposition that separates the two half-planes. For $P\in\C[t]$ let $\conj P$ denote the polynomial with conjugated coefficients.

\begin{lemma}[Factorisation certificate]\label[lemma]{lem:certificate}
Let $A,D\in\R[t]$ with $\deg D=2m\ge2$ and $\deg A\le2m-2$. Suppose $D$ has no real roots and leading coefficient $\lambda$. There is a unique monic $U\in\C[t]$ of degree $m$ whose roots lie in the open upper half-plane such that $D=\lambda U\conj U$, and a unique $W\in\C[t]$ with $\deg W<m$ such that
\begin{equation}\label{eq:bezout}
 A=\lambda\bigl(W\conj U+\conj WU\bigr).
\end{equation}
If $w_{m-1}$ is the coefficient of $t^{m-1}$ in $W$, then $w_{m-1}=S(A,D)$.
\end{lemma}

\begin{proof}
The roots of the real polynomial $D$ come in conjugate pairs with equal multiplicities and none is real, so exactly $m$ of them, counted with multiplicity, lie in the upper half-plane. These roots determine the monic polynomial $U$ uniquely and give $D=\lambda U\conj U$. The polynomials $U$ and $\conj U$ have no common root, hence are coprime, so the proper rational function $A/(\lambda U\conj U)$ has a unique decomposition $W/U+V/\conj U$ with $\deg W,\deg V<m$. Conjugating the coefficients of the identity $A/\lambda=W\conj U+VU$ and using uniqueness gives $V=\conj W$, which is \eqref{eq:bezout}. All poles of $A/D$ in the upper half-plane are poles of $W/U$, and $W/U=w_{m-1}/t+O(t^{-2})$ at infinity since $U$ is monic, so the sum of the residues of $W/U$, which is $S(A,D)$, equals $w_{m-1}$.
\end{proof}

Comparing the coefficients of $t^{2m-1}$ in \eqref{eq:bezout} gives $w_{m-1}+\conj{w_{m-1}}=0$, in agreement with \cref{lem:residue}. A decision procedure needs the certificate as a system of polynomial equations and inequalities in real unknowns. To keep the equations quadratic in the unknowns, introduce auxiliary roots $\zeta_j=a_j+ib_j$ with $b_j>0$ and intermediate polynomials $U_j$. Define
\begin{equation}\label{eq:recurrence}
 U_0=1,\qquad U_j=\bigl(t-(a_j+ib_j)\bigr)U_{j-1}\quad(1\le j\le m),\qquad U=U_m.
\end{equation}
Splitting \eqref{eq:recurrence}, $D=\lambda U\conj U$ and \eqref{eq:bezout} into real and imaginary parts gives $O(m^2)$ real polynomial equations of degree at most two in $O(m^2)$ real unknowns, with coefficients polynomial in the coefficients of $A$ and $D$. Under the hypotheses of \cref{lem:certificate}, the system with $b_j>0$ has a solution, and all solutions give the same $U$, $W$ and hence $w_{m-1}$. The auxiliary roots may repeat, and their ordering may vary.

\subsection{The GAS set is semialgebraic}

For fixed $d$ let $G_d\subseteq\R^{2d+2}$ be the set of coefficient vectors $(a_{j,k})$ of pairs $(f_1,f_2)$ of homogeneous polynomials of degree $d$ for which the origin of \eqref{eq:system} is GAS.

\begin{proposition}\label[proposition]{prop:semialgebraic}
For every $d\ge1$, $G_d$ is a semialgebraic set defined by a quantifier-free formula whose polynomials have integer coefficients.
\end{proposition}

\begin{proof}
If $d$ is even, $G_d=\varnothing$ by \cref{cor:even}. Let $d$ be odd. The following three formulas have the coefficients $a_{j,k}$ as free variables and integer coefficients. $\Phi_{\mathrm{rays}}$ is $\exists x,y\,(x^2+y^2=1\wedge K(x,y)=0)$, which expresses $Z\ne\varnothing$. $\Phi_{\mathrm{bad}}$ is $\exists x,y\,(x^2+y^2=1\wedge K(x,y)=0\wedge H(x,y)\ge0)$, which expresses that $R\ge0$ at some point of $Z$. $\Phi_{\mathrm{rot}}$ existentially quantifies the auxiliary variables in the certificate of \cref{lem:certificate} subject to the additional conditions $\lambda\ne0$, $b_j>0$ and $B(0)\Ima w_{m-1}>0$, where $\lambda=K(0,1)$ and $B(0)=K(1,0)$ are polynomials in the $a_{j,k}$. By \cref{thm:criterion}, \cref{lem:residue} and \cref{lem:certificate},
\[
 G_d=\bigl\{a:\ (\Phi_{\mathrm{rays}}\wedge\neg\Phi_{\mathrm{bad}})\vee\Phi_{\mathrm{rot}}\bigr\}.
\]
Indeed, a vertical invariant ray gives $\lambda=K(0,1)=0$. Any other invariant ray gives a real root of $B$ and hence of $D$, which is incompatible with $D=\lambda U\conj U$ for $\lambda\ne0$ and $b_j>0$. Thus if $Z\ne\varnothing$, $\Phi_{\mathrm{rot}}$ is false and the right-hand side reduces to $R<0$ on $Z$. If $Z=\varnothing$, then $\Phi_{\mathrm{rays}}$ is false and $\Phi_{\mathrm{rot}}$ holds exactly when $\sigma\Ima S(A,D)>0$, that is, when $I<0$. The right-hand side is a first-order formula over the ordered field $\R$ with integer coefficients, so by Tarski--Seidenberg quantifier elimination \cite[Chapter~14]{BPR2006} it is equivalent to a quantifier-free formula with integer coefficients.
\end{proof}

\subsection{Two examples}

\begin{example}[A GAS cubic with no polynomial Lyapunov function]\label[example]{ex:LF}
Liu and Fitzsimmons \cite[Theorem~II.2]{LiuFitzsimmons2026} consider
\[
 f_1=4x^3-x^2y-6xy^2-y^3,\qquad f_2=x^3+4x^2y+xy^2-6y^3,
\]
and prove that the origin is GAS although no polynomial Lyapunov function exists, nor even a local real-analytic one. Here
\[
 H=2(x^2+y^2)(2x^2-3y^2),\qquad K=(x^2+y^2)^2,
\]
so $\Omega\equiv1$, $Z=\varnothing$, $R(\theta)=2(2\cos^2\theta-3\sin^2\theta)$, and
\[
 I=\int_0^{2\pi}2(2\cos^2\theta-3\sin^2\theta)\dd\theta=2(2\pi-3\pi)=-2\pi<0 .
\]
This confirms GAS by \cref{thm:criterion}\ref{crit:rotation}. As Korda \cite[Example~20.4]{Korda2026supp} observes, $A=-6t^4-2t^2+4$ and $D=(1+t^2)^3$ give $A/D=(4-6t^2)/(1+t^2)^2$ after cancellation. The triple root $i$ of $D$ is a double pole of $A/D$, with $S(A,D)=\Res_i(A/D)=i/2$.
\end{example}

\begin{example}[The equality case and repeated roots]\label[example]{ex:equality}
For $a\in\Q$ let $f_1=(ax-y)(x^2+y^2)$ and $f_2=(x+ay)(x^2+y^2)$. Then $H=a(x^2+y^2)^2$ and $K=(x^2+y^2)^2$, so $R\equiv a$, $\Omega\equiv1$ and $I=2\pi a$. The origin is GAS exactly when $a<0$. At $a=0$ every nonzero solution is periodic, which is why $I=0$ is rejected in \cref{thm:criterion}. In the certificate, $D=(1+t^2)^3$ has the triple root $i$ in the upper half-plane, $U=(t-i)^3$, and $W=-ai(t-i)^2/2$ satisfies \eqref{eq:bezout}. Hence $w_2=-ai/2$, giving $I=-4\pi\Ima w_2=2\pi a$.
\end{example}

\section{Fixed degree: constant-depth threshold circuits}\label{sec:fixed}

At fixed degree, \cref{prop:semialgebraic} reduces GAS to the signs of
finitely many fixed integer polynomials. We use this description to
obtain a uniform $\TC$ upper bound. For odd degrees we prove completeness
by encoding a majority vote in the determinant of a $2\times2$ matrix.

\begin{theorem}\label{thm:fixed}
For every fixed $d\ge1$, $\HGAS(2,d)\in\TC$ (DLOGTIME-uniform). In particular $\HGAS(2,d)\in\PTIME$.
\end{theorem}

\begin{proof}
By \cref{prop:semialgebraic}, membership in $G_d$ is a Boolean function
$\beta$ of the signs of polynomials $g_1,\dots,g_N\in\Z[a_{1,0},\dots,a_{2,d}]$.
The polynomials, their degrees $e_i$ and $\beta$ depend only on $d$.
Write $a_{j,k}=p_{j,k}/q_{j,k}$ in the equal-width blocks of
\cref{sec:prelim}, with at most $n$ bits per integer.
Uniform $\AC$ circuits check the format, reject zero denominators and
make every denominator positive by flipping both signs when necessary.
With $Q=\prod_{j,k}q_{j,k}>0$ we have
\[
 \sgn g_i(a)=\sgn\tilde g_i(p,q),\qquad\tilde g_i(p,q):=Q^{e_i}g_i\bigl(p_{1,0}/q_{1,0},\dots,p_{2,d}/q_{2,d}\bigr),
\]
where $\tilde g_i$ is an integer polynomial in the $4d+4$ input integers.
Each monomial uses a constant number of factors, and each polynomial
has a constant number of terms. The intermediate integers have $O(n)$
bits. DLOGTIME-uniform $\TC$ circuits compute their products, sums
and signs \cite{Vollmer1999}. Composing a constant number of these
circuits with $\beta$ gives the bound.
\end{proof}

\begin{remark}[Scope of the bound]\label[remark]{rem:fixed}
\begin{enumerate}
\item Uniformity here concerns the input bit length for each fixed $d$.
Quantifier elimination may produce many polynomials of high degree as $d$
grows. \Cref{sec:uniform} treats $d$ as part of the input.
\item For $d=1$, the field $f=(ax+by,cx+ey)$ is GAS exactly when
$a+e<0$ and $ae-bc>0$. The determinant test alone will give the lower bound.
\item Je\v r\'abek proved that uniform $\TC$ circuits can approximate
roots of constant-degree polynomials \cite{Jerabek2012}.
The proof above uses only integer arithmetic.
\end{enumerate}
\end{remark}

At odd degree the bound of \cref{thm:fixed} cannot be improved: GAS is as hard as every problem in $\TC$. The reason is that a circuit in $\TC$ is built from majority votes. It therefore suffices to compute one majority vote by a single stability test, using a reduction so simple that it only copies input bits. Every majority gate of a circuit can then be replaced by a stability test. Reductions computed by constant-depth circuits go back to Chandra, Stockmeyer and Vishkin, who used them to compare problems such as parity, sorting and integer multiplication \cite{ChandraStockmeyerVishkin1984}. One consequence is that polynomial-size constant-depth circuits of AND, OR and NOT gates cannot decide GAS at odd degree, because they cannot compute parity \cite{FurstSaxeSipser1984,Hastad1986}.

Here is the idea. For integers $a,b\ge0$ and $e\ge1$, the linear field $(-ax+by,\,x-ey)$ is GAS exactly when $ae>b$. One comparison of a product with an integer must therefore count the ones in a bit string $w$. Place the bit $w_i$ at the binary position $k\sigma_i$ of $a$, where the integers $k$, $\sigma_1<\dots<\sigma_n$ and $L=\sigma_n$ are chosen in the proof of \cref{lem:sidon}, and put ones at the mirrored positions $k(L-\sigma_j)$ of $e$. At position $kL$, the product $ae$ then contains the number of ones in $w$. The remaining terms $w_i2^{k(L+\sigma_i-\sigma_j)}$ with $i\ne j$ are cross terms. Since the $\sigma_i$ form a Sidon set, in which all differences $\sigma_i-\sigma_j$ with $i\ne j$ are distinct, the cross terms occupy distinct digit blocks. Those above position $kL$ are copies of input bits, so $b$ can copy them as well, and those below are too small to matter. With this choice of $b$, the comparison $ae>b$ holds exactly when at least $t$ bits are one (\cref{lem:sidon}). Kaveh \cite{Kaveh2017} observed that a middle block of a binary product can count the input bits, and Elegia \cite{Elegia2025} used a Sidon set to separate the cross terms in a test of exact equality. We adapt both ideas to a strict inequality.

We now fix the terms used in the lemma and the theorem. Let $\mathrm{MAJORITY}$ consist of the strings $w_1\cdots w_n$ with
$n\ge1$ and $\sum_i w_i\ge n/2$. We use majority gates with this tie
convention and set the output of a gate with no inputs to zero.
A \emph{projection} assigns each output bit a constant or
an unchanged input bit. We call it \emph{uniform} if first-order
formulas with order and $\mathrm{BIT}$ specify the choice from the input
length and output position. Such maps are computable by DLOGTIME-uniform
$\AC$ circuits \cite{BarringtonImmermanStraubing1990}.
For the projection we use a sign bit and a common number of magnitude
bits, allowing leading zeros and reading $-0$ as $0$.

A language $X$ is \emph{complete
for $\TC$ under $\AC$ Turing reductions} if $X\in\TC$ and every
language in $\TC$ is decided by a DLOGTIME-uniform family of
polynomial-size, constant-depth circuits with unbounded fan-in AND
and OR gates, negations and oracle gates for $X$
\cite[Chapter~1]{Vollmer1999}. Such a circuit can use the answer to
one query in forming another.

\begin{lemma}[Counting with one product]\label[lemma]{lem:sidon}
Let $n\ge1$ and $1\le t\le n$. There are a positive integer $e$ and maps $a,b\colon\{0,1\}^n\to\N$ such that, for every $w\in\{0,1\}^n$,
\begin{equation}\label{eq:sidon}
 a(w)\,e>b(w)\iff w_1+\dots+w_n\ge t .
\end{equation}
The three integers have $O(n^3\log(n+1))$ binary digits. The digits
of $e$ are constants, and each digit of $a(w)$ and $b(w)$ is a
constant or an input bit. If $t$ is first-order definable from $n$,
as for $t=\lceil n/2\rceil$, the map $w\mapsto(a(w),b(w),e)$ is a
uniform projection.
\end{lemma}

\begin{proof}
Let $W=2n^2+1$ and $\sigma_i=Wi+i^2$ for $1\le i\le n$.
Since $0<i^2+j^2<W$, equality of two sums
$\sigma_i+\sigma_j=\sigma_{i'}+\sigma_{j'}$ gives
$i+j=i'+j'$ and $i^2+j^2=i'^2+j'^2$.
The two pairs thus have the same sum and product, so
$\{i,j\}=\{i',j'\}$. In particular, if
$\sigma_i-\sigma_j=\sigma_{i'}-\sigma_{j'}$ and $i\ne j$, then
$\{i,j'\}=\{i',j\}$ forces $i=i'$ and $j=j'$.
Let $L=\sigma_n$, $k=\lceil\log_2(n+1)\rceil$ and set
\[
 a(w)=\sum_{i=1}^nw_i\,2^{k\sigma_i},\qquad e=\sum_{j=1}^n2^{k(L-\sigma_j)} .
\]
Then
\[
 a(w)\,e=\sum_{i,j=1}^nw_i\,2^{k(L+\sigma_i-\sigma_j)}=h(w)+2^{kL}\sum_{i=1}^nw_i+l(w),
\]
where $h(w)$ collects the terms with $i>j$ and $l(w)$ the terms with $i<j$. The exponents occurring in $h$ are pairwise distinct multiples of $k$, all at least $k(L+1)$, so every binary digit of $h(w)$ is $0$ or one of the $w_i$. The exponents occurring in $l$ are pairwise distinct and smaller than $kL$, so $0\le l(w)\le2^{kL}-1$. Put
\[
 b(w)=h(w)+(t-1)\,2^{kL}+\bigl(2^{kL}-1\bigr).
\]
Since $t-1<2^k$, the three summands occupy disjoint digit positions. Moreover
\[
 a(w)\,e-b(w)=2^{kL}\Bigl(\sum_{i=1}^nw_i-t\Bigr)+l(w)+1,\qquad1\le l(w)+1\le2^{kL},
\]
so the difference is positive if and only if $\sum_iw_i\ge t$, which is \eqref{eq:sidon}.

All exponents are below $2kL$, where $L=2n^3+n^2+n$.
Counting from the least significant bit at position zero, $a$ copies
$w_i$ at $k\sigma_i$ and $b$ copies it at each $k(L+\sigma_i-\sigma_j)$
with $i>j$. The ones of $e$ occur at $k(L-\sigma_j)$.
Below position $kL$, $b$ has all ones. The next $k$ positions encode
$t-1$. All unspecified digits are zero.

For $n=1$ the projection is fixed. For $n\ge2$ the highest set bit
of $n$ determines its bit length $k$. Represent polynomially bounded
indices by tuples of fixed length.
Order and $\mathrm{BIT}$ suffice to define addition and multiplication
on these indices \cite[Section~2.3 and footnote~4]{HesseAllenderBarrington2002}.
Thus the position tests are first-order formulas. For each output
position a uniform $\AC$ circuit evaluates the tests in parallel and
takes the OR of the constant-one test and the bits $w_i$ masked by
their selection tests. At most one source is selected. This proves
uniformity without requiring the circuit description algorithm to
multiply indices in logarithmic time.
\end{proof}

\begin{theorem}[$\TC$-completeness at fixed odd degree]\label{thm:fixedcomplete}
For every odd $d\ge1$, $\mathrm{MAJORITY}$ reduces to $\HGAS(2,d)$ by a uniform projection. Consequently $\HGAS(2,d)$ is complete for $\TC$ under $\AC$ Turing reductions, and $\HGAS(2,d)\notin\AC$. For even $d$, $\HGAS(2,d)=\varnothing$.
\end{theorem}

\begin{proof}
For $w\in\{0,1\}^n$ with $n\ge1$, take $t=\lceil n/2\rceil$ and
$a=a(w)$, $b=b(w)$, $e$, $k$ and $L$ from \cref{lem:sidon}.
Pad every numerator and denominator magnitude with leading zeros to
$2^{4k+3}$ bits. This width is polynomial in $n$ and exceeds
$2kL\le8n^4$ since $n<2^k\le2n$. The empty string maps separately
to the non-GAS field $(x^d,y^d)$.

We first treat $d=1$. Consider the linear field
\begin{equation}\label{eq:hardlinear}
 f_1=-a\,x+b\,y,\qquad f_2=x-e\,y .
\end{equation}
The trace is $-(a+e)<0$ and the determinant is $ae-b$.
The linear stability criterion and \eqref{eq:sidon} give GAS exactly
when $w\in\mathrm{MAJORITY}$. The coefficient list $(-a,b,1,-e)$
has fixed signs and unit denominators, so this map is a uniform projection.

For odd $d\ge3$ put $g=x^{d-1}+y^{d-1}$ and $F=gf$.
Multiplication by $g$ scales $H$ and $K$ by the same positive factor
on the unit circle. It preserves $Z$, the signs of $R$ on $Z$ and
the quotient $R/\abs\Omega$ off $Z$. By \cref{thm:criterion} the
origin is GAS for $F$ exactly when it is GAS for $f$. We have
\[
 F_1=-a\,x^d+b\,x^{d-1}y-a\,xy^{d-1}+b\,y^d,\qquad F_2=x^d-e\,x^{d-1}y+xy^{d-1}-e\,y^d,
\]
where the four monomials are distinct for $d\ge3$.
Every coefficient belongs to $\{0,-a,b,1,-e\}$, so the map to $F$
is again a uniform projection.

To simulate a uniform $\TC$ circuit, give each majority gate two
slots per possible incoming wire. Let $N$ be the size of the common
address space for these wires, a power of two bounded by a polynomial
in the circuit input length. A wire carrying $w$ supplies $(w,w)$
and an absent wire supplies $(0,1)$. If $r$ wires are present and $s$
carry a one, the padded count is $2s+N-r$. It reaches $N$ exactly when
$2s\ge r$. The circuit's connection predicate determines the slots
without computing $r$. Replace each majority gate by the same uniform
$\AC$ projection on $2N$ bits followed by an oracle gate for $\HGAS(2,d)$.
When $r=0$ the padding gives a tie. To reject in this case, take the
AND of the oracle answer and the OR of all wire-presence bits.
The resulting circuit family is DLOGTIME-uniform, has polynomial size
and constant depth. Together with \cref{thm:fixed} this proves
completeness under $\AC$ Turing reductions.

If $\HGAS(2,d)$ belonged to $\AC$, the simulation would put parity
in $\AC$, contradicting the circuit lower bound
\cite[Chapter~3]{Vollmer1999}. The even-degree case follows from
\cref{cor:even}.
\end{proof}

The linear fields in \eqref{eq:hardlinear} have real eigenvalues
since their characteristic discriminant is $(a-e)^2+4b\ge0$.
Thus the lower bound already holds for fields with invariant rays.
At variable degree the reductions in \cref{sec:hardness} use rotating
fields.

\section{Variable degree: reduction to \texorpdfstring{$\PosSLP$}{PosSLP}}\label{sec:uniform}

For variable $d$, the degree bound for $iS(A,D)$ in \cref{lem:residue} grows exponentially with $d$. We decide its sign by constructing a polynomial-size straight-line program. After preprocessing and Hermite reduction, we approximate the sum of residues by Newton iteration in a quotient algebra. A separation bound specifies how many iterations suffice for an exact sign test, including the case of equality.

\subsection{Preprocessing}

\begin{lemma}[Preprocessing]\label[lemma]{lem:preprocessing}
There is a polynomial-time algorithm which, given $(d,a)$ as in \cref{def:problems}, either decides whether $(d,a)\in\HGAS_2$, or certifies that $d$ is odd and $Z=\varnothing$ and outputs $A,D\in\Z[t]$ and $\sigma\in\{\pm1\}$ satisfying \eqref{eq:realintegral}, with $\deg D=2m=d+3$, $\deg A\le2m-2$, $D$ without real roots, and bit sizes polynomial in the input length.
\end{lemma}

\begin{proof}
If $d$ is even, reject (\cref{cor:even}). Otherwise form $A$ and $B$ of \eqref{eq:AB} over $\Q$ and multiply both by the least common positive denominator $c$ of their coefficients; replacing $f$ by $cf$ changes neither $Z$, nor the signs of $R$ on $Z$, nor the sign of $I$, so GAS is unaffected. The bit sizes are polynomial in the input length because the dense input lists all coefficients.

If $B\equiv0$, then $K\equiv0$, so $xf_2=yf_1$ and $f_1=xg$, $f_2=yg$ for a homogeneous $g$ of degree $d-1$. Then $Z$ is the whole circle and $R(\theta)=g(\cos\theta,\sin\theta)$; GAS holds if and only if $g<0$ on the circle, that is, $g(1,t)<0$ for all real $t$ and $g(0,1)<0$. The first condition says that $g(1,t)$ has no real root and $g(1,0)<0$, which is decided by a real root count (Sturm sequences or subresultants; see \cite[Chapter~10]{BPR2006}) in polynomial time. If $g\equiv0$ then $f\equiv0$ and we reject.

If $B\not\equiv0$, then $Z\ne\varnothing$ if and only if $B$ has a real root or $K(0,1)=0$. Since $H$ and $K$ have even degree, we can test each pair of antipodal directions using a single representative. If $Z\ne\varnothing$, GAS holds if and only if $A(t_0)<0$ at every real root $t_0$ of $B$ and, when $K(0,1)=0$, also $H(0,1)<0$. Univariate root counting and sign determination \cite[Chapter~10]{BPR2006} decide these conditions in polynomial time, including the case of a common root of $A$ and $B$. If $Z=\varnothing$, output $A$, $D=(1+t^2)B$ and $\sigma=\sgn B(0)$. The stated properties follow from \cref{lem:tangent}.
\end{proof}

\subsection{Hermite reduction}

Repeated roots of $D$ complicate the residue calculation. Hermite reduction replaces $D$ by a square-free denominator while preserving every residue. We use $S(A,D)$ from \eqref{eq:S} for any proper rational function $A/D$ with no real poles, taking residues at removable singularities to be zero.

\begin{lemma}[Hermite reduction]\label[lemma]{lem:hermite}
There is a polynomial-time algorithm which, given $A,D\in\Z[t]$ with $\deg A<\deg D$ and $D\ne0$, outputs $A_1,D_1\in\Z[t]$ such that $D_1$ is square-free with the same roots as $D$, $\deg A_1<\deg D_1$, and $\Res_\zeta(A/D)=\Res_\zeta(A_1/D_1)$ for every root $\zeta$ of $D$. In particular $S(A,D)=S(A_1,D_1)$ when $D$ has no real roots.
\end{lemma}

\begin{proof}
For constant $D$ take $A_1=0$ and $D_1=1$. Otherwise let $G$ be the monic gcd of $D$ and $D'$ over $\Q$, and put $D^*=D/G$. We use the linear system for Hermite reduction \cite[Chapter~2]{Bronstein2005}. Seek $P,A_1'\in\Q[t]$ with $\deg P<\deg G$, $\deg A_1'<\deg D^*$ and
\[
 \frac AD=\Bigl(\frac PG\Bigr)'+\frac{A_1'}{D^*}.
\]
To see existence over $\C$, split the partial fractions of $A/D$ into the terms with simple poles and the terms $c/(t-\zeta)^j$ with $j\ge2$. The former have common denominator $D^*$. The latter have proper rational primitives $c(t-\zeta)^{1-j}/(1-j)$ whose denominators divide $G$. This gives the required degree bounds.

Clearing denominators yields the linear identity
\[
 AG=(P'G-PG')D^*+A_1'G^2.
\]
Equating coefficients gives a consistent rational linear system with $\deg D$ unknowns and $O(\deg D)$ equations. The gcd and quotient have polynomial bit size and are computable in polynomial time by subresultant algorithms \cite[Section~8.3]{BPR2006}. Thus the matrix and right-hand side have polynomial bit size. Rational elimination gives a solution of polynomial bit size in polynomial time, since the relevant minors have polynomial bit size by Hadamard's bound. Multiply $A_1'$ and $D^*$ by a common positive denominator to obtain $A_1,D_1\in\Z[t]$. The derivative of a rational function has zero residue at every finite point. Consequently the residues agree, and $D_1$ has precisely the roots of $D$, each simple. Moreover, if $A/D=O(t^{-2})$ at infinity, then $A_1/D_1=O(t^{-2})$ as well, since $(P/G)'=O(t^{-2})$.
\end{proof}

\subsection{The Newton sign iteration}

The residue sum $S(A,D)$ runs only over the roots of $D$ in the upper half-plane, and we cannot compute these roots exactly. Instead we compute, with rational arithmetic, a quantity that is close to $1$ at the roots in the upper half-plane and close to $0$ at those in the lower half-plane. Newton's method for the equation $x^2=1$ is the iteration $x\mapsto\tfrac12(x+1/x)$. It converges to $1$ from every starting point with $\Rea x>0$ and to $-1$ from every starting point with $\Rea x<0$, and near the limit the number of correct digits doubles at each step. Starting from $x=-i\zeta$, whose real part is $\Ima\zeta$, it therefore tells the two half-planes apart. We run the iteration at all roots simultaneously by computing in the quotient algebra $\C[z]/(D_1)$, in which arithmetic acts on each root separately.

\begin{lemma}[Scalar iteration]\label[lemma]{lem:newtonscalar}
Define rational functions $f_0(x)=x$ and $f_{k+1}=\tfrac12(f_k+1/f_k)$. Let $x\in\C$ with $\Rea x\ne0$, $s=\sgn\Rea x$, and $e=e(x)=(x-s)/(x+s)$. Then $\abs e<1$, every $f_k(x)$ is finite and nonzero, and
\begin{equation}\label{eq:fk}
 f_k(x)=s\,\frac{1+e^{2^k}}{1-e^{2^k}},\qquad f_k(x)-s=\frac{2s\,e^{2^k}}{1-e^{2^k}} .
\end{equation}
In particular $\abs{f_k(x)-s}\le4\abs{e}^{2^k}$ whenever $\abs e^{2^k}\le\tfrac12$.
\end{lemma}

\begin{proof}
$\abs{x-s}<\abs{x+s}$ is equivalent to $-2s\Rea x<2s\Rea x$, that is, to $s\Rea x>0$, which holds. For $k=0$, $s(1+e)/(1-e)=s\cdot2x/(2s)=x$. If $f_k(x)=s(1+E)/(1-E)$ with $E=e^{2^k}$, $\abs E<1$, then $f_k(x)$ is finite and nonzero and
\[
 \tfrac12\Bigl(f_k(x)+\frac1{f_k(x)}\Bigr)=\frac s2\Bigl(\frac{1+E}{1-E}+\frac{1-E}{1+E}\Bigr)=s\,\frac{1+E^2}{1-E^2},
\]
which is \eqref{eq:fk} for $k+1$. The second formula in \eqref{eq:fk} is immediate, and $\abs{1-E}\ge\tfrac12$ when $\abs E\le\tfrac12$.
\end{proof}

Now let $D_1\in\Z[z]$ be square-free of degree $n\ge2$ with no real roots, leading coefficient $\lambda_1$, and roots $\zeta_1,\dots,\zeta_n$. Consider the algebra
\[
 \Alg=\C[z]/(D_1),
\]
whose elements we represent by polynomials of degree less than $n$. Because $D_1$ is square-free, evaluation at the roots is a ring isomorphism $\mathrm{ev}:\Alg\to\C^n$, $\phi\mapsto(\phi(\zeta_j))_j$; an element is invertible if and only if all its values are nonzero. Define the linear functional
\begin{equation}\label{eq:ell}
 \ell(\phi)=\frac{[z^{n-1}](\phi\bmod D_1)}{\lambda_1},
\end{equation}
the coefficient of $z^{n-1}$ in the remainder of $\phi$ modulo $D_1$, divided by $\lambda_1$.

\begin{lemma}\label[lemma]{lem:algebra}
The following statements hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{alg:ell} For every polynomial $\phi$, $\ell(\phi)=\sum_{j=1}^n\phi(\zeta_j)/D_1'(\zeta_j)=\sum_{j=1}^n\Res_{\zeta_j}(\phi/D_1)$.
\item\label{alg:iter} Let $X_0$ be the class of $-iz$ and $X_{k+1}=\tfrac12(X_k+X_k^{-1})$. Then every $X_k$ is well defined and invertible in $\Alg$, has coefficients in $\Q(i)$, and $\mathrm{ev}(X_k)=\bigl(f_k(-i\zeta_j)\bigr)_j$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{alg:ell} Write $\phi=qD_1+\rho$ with $\deg\rho<n$. Residues of $\phi/D_1$ and $\rho/D_1$ agree at every root, and at a simple root $\Res_{\zeta_j}(\rho/D_1)=\rho(\zeta_j)/D_1'(\zeta_j)=\phi(\zeta_j)/D_1'(\zeta_j)$. The sum of all residues of $\rho/D_1$ on the Riemann sphere vanishes, and the residue at infinity is $-\lim_{z\to\infty}z\rho(z)/D_1(z)=-\rho_{n-1}/\lambda_1$. Hence $\sum_j\Res_{\zeta_j}(\rho/D_1)=\rho_{n-1}/\lambda_1=\ell(\phi)$.

\ref{alg:iter} Since $\mathrm{ev}$ is a ring isomorphism, $\mathrm{ev}(X_0)=(-i\zeta_j)_j$, and if $\mathrm{ev}(X_k)=(f_k(-i\zeta_j))_j$ with all entries nonzero and finite, then $X_k$ is invertible and $\mathrm{ev}(X_{k+1})=(\tfrac12(f_k(-i\zeta_j)+1/f_k(-i\zeta_j)))_j=(f_{k+1}(-i\zeta_j))_j$. The entries are nonzero and finite by \cref{lem:newtonscalar}, because $\Rea(-i\zeta_j)=\Ima\zeta_j\ne0$. The coefficients stay in $\Q(i)$ because $D_1\in\Z[z]$ and inversion in $\Alg$ is linear algebra over $\Q(i)$.
\end{proof}

The iteration in \cref{lem:algebra}\ref{alg:iter} is the Newton iteration for the matrix sign function \cite{Roberts1980,Higham2008} (see also the survey \cite{KenneyLaub1995}) applied to $-i$ times the companion matrix of $D_1$; the formulation in $\Alg$ makes the convergence analysis scalar.

\subsection{Convergence}

For the rest of the section let $D_1\in\Z[z]$ be square-free of degree $n\ge2$ with no real roots and let $A_1\in\Z[z]$ have degree less than $n$. Write $\tau,\tau_1$ for their respective nonnegative integer bit sizes, with $\tau_1=0$ if $A_1=0$. For positive integers $r$ set $\nu(r)=\lceil\log_2 r\rceil$, the bit length of $r-1$ with $\nu(1)=0$. Define
\begin{equation}\label{eq:params}
\begin{aligned}
 \sigma_0&=n\bigl(\tau+2\nu(n+1)\bigr),\qquad p_1=\sigma_0+2\tau+3,\\
 p_2&=\nu(n)+\tau_1+(n-1)(\tau+2+\sigma_0).
\end{aligned}
\end{equation}
Let $X_k$ be as in \cref{lem:algebra} and define the Gaussian rationals
\begin{equation}\label{eq:Sk}
 S_k=\ell\bigl(A_1\cdot\tfrac12(1+X_k)\bigr)\qquad(k\ge0),
\end{equation}
where the product is taken in $\Alg$.

\begin{proposition}[Doubly exponential convergence]\label[proposition]{prop:convergence}
For every $k\ge p_1+2$,
\[
 \abs{S_k-S(A_1,D_1)}\le2n\,2^{p_2}\exp\bigl(-2^{\,k-p_1-1}\bigr).
\]
Consequently, for any integer $B\ge1$, we have $\abs{S_k-S(A_1,D_1)}\le2^{-B}$ whenever $k\ge p_1+1+\nu\bigl(B+p_2+\nu(2n)\bigr)$.
\end{proposition}

\begin{proof}
Let $s_j=\sgn\Ima\zeta_j$. By \cref{lem:algebra}, $\mathrm{ev}(A_1\cdot\tfrac12(1+X_k))=\bigl(A_1(\zeta_j)\tfrac12(1+f_k(-i\zeta_j))\bigr)_j$, so
\[
 S_k=\sum_{j=1}^n\frac{A_1(\zeta_j)}{D_1'(\zeta_j)}\cdot\frac{1+f_k(-i\zeta_j)}2,\qquad
 S(A_1,D_1)=\sum_{j=1}^n\frac{A_1(\zeta_j)}{D_1'(\zeta_j)}\cdot\frac{1+s_j}2,
\]
the second identity because $\tfrac12(1+s_j)$ is $1$ for upper-half-plane roots and $0$ otherwise. Hence
\begin{equation}\label{eq:errorsum}
 S_k-S(A_1,D_1)=\frac12\sum_{j=1}^n\frac{A_1(\zeta_j)}{D_1'(\zeta_j)}\bigl(f_k(-i\zeta_j)-s_j\bigr).
\end{equation}

\emph{Root geometry.} By \cref{lem:polyfacts}\ref{pf:cauchy}, $\abs{\zeta_j}\le1+2^\tau$. By \cref{lem:polyfacts}\ref{pf:landau} and~\ref{pf:mahler},
\[
 \sep(D_1)>\sqrt3\,n^{-(n+2)/2}\bigl(\sqrt{n+1}\,2^\tau\bigr)^{1-n}\ge2^{-\sigma_0},
\]
since $\tfrac{n+2}2\log_2n+(n-1)\tau+\tfrac{n-1}2\log_2(n+1)\le n\tau+(n+\tfrac12)\log_2(n+1)\le\sigma_0$. Because $D_1$ has real coefficients and no real roots, $\conj{\zeta_j}$ is a root distinct from $\zeta_j$, so $2\abs{\Ima\zeta_j}\ge\sep(D_1)$ and $\abs{\Ima\zeta_j}\ge2^{-\sigma_0-1}$.

\emph{Contraction factor.} Put $x=-i\zeta_j$, so $\Rea x=\Ima\zeta_j$ and $s_j=\sgn\Rea x$. With $e=e(x)$ as in \cref{lem:newtonscalar},
\[
\begin{aligned}
 \abs e^2&=\frac{\abs{x-s_j}^2}{\abs{x+s_j}^2}=1-\frac{4s_j\Rea x}{\abs{x+s_j}^2}
 =1-\frac{4\abs{\Ima\zeta_j}}{\abs{x+s_j}^2}\\
 &\le1-\frac{4\cdot2^{-\sigma_0-1}}{(2+2^\tau)^2}\le1-2^{-\sigma_0-2\tau-3}=1-2^{-p_1},
\end{aligned}
\]
using $\abs{x+s_j}\le\abs{\zeta_j}+1\le2+2^\tau\le2^{\tau+2}$. Hence $\abs e\le\exp(-2^{-p_1-1})$ and $\abs e^{2^k}\le\exp(-2^{k-p_1-1})$. For $k\ge p_1+2$ this is at most $\exp(-2)<\tfrac12$, so \cref{lem:newtonscalar} gives $\abs{f_k(-i\zeta_j)-s_j}\le4\exp(-2^{k-p_1-1})$.

\emph{Residue size.} $\abs{A_1(\zeta_j)}\le n2^{\tau_1}(2+2^\tau)^{n-1}\le2^{\log_2n+\tau_1+(n-1)(\tau+2)}$, and $\abs{D_1'(\zeta_j)}=\abs{\lambda_1}\prod_{l\ne j}\abs{\zeta_j-\zeta_l}\ge\sep(D_1)^{n-1}\ge2^{-\sigma_0(n-1)}$. Therefore $\abs{A_1(\zeta_j)/D_1'(\zeta_j)}\le2^{p_2}$.

Substitution into \eqref{eq:errorsum} gives the first bound. The stated choice of $k$ ensures $k\ge p_1+2$ and $2^{k-p_1-1}\ge B+p_2+\nu(2n)$. The second bound follows from $\exp(-u)\le2^{-u}$ for $u\ge0$.
\end{proof}

The parameters $p_1$ and $p_2$ are polynomially bounded in $n$, $\tau$ and $\tau_1$. Thus even for $B=2^q$, the required number of iterations is polynomial in these parameters and $q$.

\subsection{A separation bound}

To distinguish zero from a small nonzero residue sum, we form the product of all nonzero subset sums of the residues after clearing denominators. This product is a nonzero integer. Upper bounds on its other factors then give a lower bound on the factor of interest.

\begin{lemma}[Separation]\label[lemma]{lem:separation}
In the setting of \cref{prop:convergence}, put
\begin{equation}\label{eq:q}
\begin{aligned}
 L_\Delta&=(n^2+2n-2)\tau+n(n-1)(\tau+2),\\
 q&=n+\nu\bigl(L_\Delta+\nu(n)+p_2\bigr).
\end{aligned}
\end{equation}
Then $q$ is polynomially bounded in $n$, $\tau$, $\tau_1$, and either $S(A_1,D_1)=0$ or $\abs{S(A_1,D_1)}\ge2^{-2^q}$.
\end{lemma}

\begin{proof}
Write $c_j=A_1(\zeta_j)/D_1'(\zeta_j)$ and, for $T\subseteq\{1,\dots,n\}$, $S_T=\sum_{j\in T}c_j$; then $S(A_1,D_1)=S_{T_0}$ for $T_0=\{j:\Ima\zeta_j>0\}$.

\emph{Denominators.} Put $\Delta=\abs{\disc D_1}\,\abs{\lambda_1}^{n^2}$. Since $D_1$ is square-free, $\Delta$ is a positive integer. Each $\lambda_1\zeta_j$ is a root of the monic integer polynomial $\lambda_1^{n-1}D_1(t/\lambda_1)$ and hence an algebraic integer. As $\deg A_1\le n-1$ and $\deg D_1'=n-1$, the numbers $\lambda_1^{n-1}A_1(\zeta_j)$ and $\lambda_1^{n-1}D_1'(\zeta_j)$ are algebraic integers. From $D_1'(\zeta_j)=\lambda_1\prod_{l\ne j}(\zeta_j-\zeta_l)$ and $\disc D_1=\lambda_1^{2n-2}\prod_{j<l}(\zeta_j-\zeta_l)^2$ we get $\prod_jD_1'(\zeta_j)=\pm\lambda_1^{2-n}\disc D_1$, hence
\[
 \frac{\disc D_1}{D_1'(\zeta_j)}=\pm\lambda_1^{n-2}\prod_{l\ne j}D_1'(\zeta_l),
\]
and $\lambda_1^{(n-1)^2}$ times the right-hand side is an algebraic integer. Therefore
\[
 \Delta c_j=\pm\lambda_1^{\,n^2+n-2}\,A_1(\zeta_j)\prod_{l\ne j}D_1'(\zeta_l)
\]
is an algebraic integer for every $j$, because $n^2+n-2\ge(n-1)+(n-1)^2$ powers of $\lambda_1$ are available and $(n-1)+(n-1)^2$ suffice. Hence every $\Delta S_T$ is an algebraic integer.

\emph{An integer polynomial.} Let $\Psi(X)=\prod_{T}(X-\Delta S_T)$, the product over all $2^n$ subsets. Its coefficients are symmetric functions of algebraic integers, hence algebraic integers. Let $F$ be the splitting field of $D_1$. By the uniqueness of partial fractions, as in the proof of \cref{lem:residue}, each $\varsigma\in\mathrm{Gal}(F/\Q)$ permutes the $c_j$ in the same way as it permutes the roots, hence permutes the family $(S_T)_T$ and fixes the coefficients of $\Psi$. Thus $\Psi\in\Z[X]$.

\emph{The bound.} Write $\Psi(X)=X^a\Psi_1(X)$ with $\Psi_1(0)\ne0$. Then $\Psi_1(0)$ is a nonzero integer, equal up to sign to the product of the nonzero numbers $\Delta S_T$, so $\abs{\Psi_1(0)}\ge1$. If $S_{T_0}\ne0$ this gives $\abs{\Delta S_{T_0}}\ge\prod_{T\ne T_0,\,S_T\ne0}\abs{\Delta S_T}^{-1}$. By the residue bound in the proof of \cref{prop:convergence}, $\abs{S_T}\le n2^{p_2}$, so $\abs{\Delta S_T}\le\Delta n2^{p_2}$, a number at least $1$ since $\Delta\ge1$. Hence
\[
 \abs{S(A_1,D_1)}\ge\Delta^{-1}\bigl(\Delta n2^{p_2}\bigr)^{-(2^n-1)}
 \ge 2^{-2^n(L_\Delta+\nu(n)+p_2)}\ge2^{-2^q}.
\]
Indeed, $\abs{\lambda_1}\le 2^\tau$ and $\abs{\zeta_j-\zeta_l}\le2(1+2^\tau)\le2^{\tau+2}$ by \cref{lem:polyfacts}\ref{pf:cauchy}. The discriminant formula therefore gives $\Delta\le2^{L_\Delta}$. The definition of $q$ gives the last inequality. All the parameters in \eqref{eq:q} are polynomially bounded and computed by integer arithmetic on the degrees and bit sizes.
\end{proof}

\subsection{The reductions}

\begin{theorem}\label{thm:intsign}
$\INTSIGN\redm\PosSLP$.
\end{theorem}

\begin{proof}
Reject malformed inputs and $D=0$ by outputting a fixed negative instance of $\PosSLP$. Check the degree condition and count the real roots of $D$ in polynomial time. If either side condition fails or $D$ is constant, output the same negative instance. Indeed, for a valid input with constant $D$ we have $A=0$. Otherwise apply \cref{lem:hermite} to obtain $A_1,D_1$ with $S(A,D)=S(A_1,D_1)$. Let $n=\deg D_1\ge2$, take $p_1,p_2,q$ from \eqref{eq:params} and \eqref{eq:q}, and put
\[
 \varepsilon=2^{-2^q-2},\qquad k=p_1+1+\nu\bigl(2^q+2+p_2+\nu(2n)\bigr).
\]
By \cref{prop:convergence}, $\abs{S_k-S(A_1,D_1)}\le\varepsilon$. The number $k$ is polynomially bounded in the input length. Computing it takes polynomial time since $2^q$ has $q+1$ bits. We use $\varepsilon$ only in the analysis.

\emph{The straight-line program.} Each iterate belongs to $\Q(i)[z]/(D_1)$, a vector space over $\Q$ with basis $1,z,\dots,z^{n-1},i,iz,\dots,iz^{n-1}$. Addition and multiplication, including reduction modulo $D_1$, require polynomially many rational operations. To invert $X=X_j$, form the $2n\times2n$ rational matrix $M_X$ of multiplication by $X$ by multiplying each basis vector by $X$. Then the coordinate vector of $X^{-1}$ is $\adj(M_X)e_1/\det M_X$, where $e_1$ represents the constant $1$. The determinant is nonzero by \cref{lem:algebra}\ref{alg:iter}. Berkowitz's division-free circuits \cite{Berkowitz1984} compute the determinant and, by application to the minors, the adjugate, with polynomially many gates.

Represent a rational number by a pair $(u,v)$ of integers with $v\ne0$. We implement addition, subtraction and multiplication by
\[
 (u,v)\pm(u',v')=(uv'\pm u'v,vv'),\qquad (u,v)(u',v')=(uu',vv'),
\]
and take reciprocals of nonzero rationals by swapping entries. Each input integer is built from $1$ by binary doubling, addition and subtraction. Reusing gate outputs, we thus construct in polynomial time a division-free straight-line program computing integers $N,M$ with $M\ne0$ and $\Ima S_k=N/M$ by \eqref{eq:Sk}. The reduction writes the gates of the program without evaluating their potentially large integer outputs. An additional $q$ squarings starting from $2$, followed by one doubling, compute $E=2^{2^q+1}$.

\emph{The query.} By \cref{lem:residue}, $\int_{\R}A/D\dd t=-2\pi\Ima S(A,D)$, so $(A,D)\in\INTSIGN$ if and only if $\Ima S(A,D)<0$. By \cref{lem:separation}, either $S(A,D)=0$ or $\abs{\Ima S(A,D)}\ge2^{-2^q}=4\varepsilon$. In the first case $\abs{\Ima S_k}\le\varepsilon$. In the second case $\Ima S_k$ has the sign of $\Ima S(A,D)$ and $\abs{\Ima S_k}\ge3\varepsilon$. Hence
\[
 (A,D)\in\INTSIGN\iff\Ima S_k<-2\varepsilon\iff\frac NM<-2^{-2^q-1}\iff-2^{2^q+1}NM-M^2>0,
\]
the last step by multiplying with $2^{2^q+1}M^2>0$. The output of the reduction is the straight-line program computing $-E\cdot N\cdot M-M\cdot M$.
\end{proof}

\begin{theorem}\label{thm:posslp}
$\HGAS_2\redm\PosSLP$.
\end{theorem}

\begin{proof}
Run the algorithm of \cref{lem:preprocessing}. If it decides membership, output a fixed positive or negative instance of $\PosSLP$ accordingly. Otherwise it outputs $A,D,\sigma$ with $I=-4\pi\sigma\Ima S(A,D)$ by \eqref{eq:Ialgebraic}, and $(d,a)\in\HGAS_2$ if and only if $\sigma\Ima S(A,D)>0$ by \cref{thm:criterion}\ref{crit:rotation}. Proceed exactly as in the proof of \cref{thm:intsign} to obtain $N,M,E$ and $\varepsilon$. Then
\[
 (d,a)\in\HGAS_2\iff\sigma\Ima S_k>2\varepsilon\iff\sigma\,2^{2^q+1}NM-M^2>0,
\]
and the output is the straight-line program computing $\sigma E\cdot N\cdot M-M\cdot M$.
\end{proof}

\begin{corollary}\label[corollary]{cor:CH}
$\HGAS_2$ and $\INTSIGN$ belong to $\PTIME^{\PosSLP}\subseteq\PTIME^{\PP^{\PP^{\PP}}}\subseteq\CH\subseteq\PSPACE$.
\end{corollary}

\begin{proof}
Combine \cref{thm:posslp,thm:intsign} with \eqref{eq:posslpCH}.
\end{proof}

\begin{proposition}\label[proposition]{prop:etr}
$\HGAS_2\in\ETR\cap\coETR$.
\end{proposition}

\begin{proof}
Run \cref{lem:preprocessing}. When it decides membership, output a fixed true or false sentence as appropriate. Otherwise $Z=\varnothing$ and the sentence $\Phi_{\mathrm{rot}}$ in the proof of \cref{prop:semialgebraic} expresses membership. Using \eqref{eq:recurrence} to form the factors successively gives $O(m^2)$ real variables and $O(m^2)$ atomic formulas of degree at most two in these variables, with polynomially many monomials and integer coefficients of polynomial bit size. This gives a polynomial-time reduction to the existential theory of the reals.

For the complement, reverse the answers in the decided cases. In the rotating case, replace $B(0)\Ima w_{m-1}>0$ by $B(0)\Ima w_{m-1}\le0$. By \cref{lem:certificate}, witnesses to the factorisation exist and all give the same $U$ and $W$, regardless of the order of the auxiliary roots. Hence the modified sentence holds exactly when $I\ge0$.
\end{proof}

\begin{remark}\label[remark]{rem:upper}
Two recent preprints report the inclusion $\ETR\subseteq\CH$ \cite[Theorem~1.13]{Bhargav2026}, \cite{Meiburg2026}. This inclusion would also give $\HGAS_2\in\CH$ via \cref{prop:etr}. Our many-one reductions to $\PosSLP$ and the bound in \cref{cor:CH} are independent of both preprints. Write $\mathsf{BPP}$ for the problems decidable by a randomized polynomial-time algorithm with error probability at most $1/3$ on every input. If the stronger bound for $\PosSLP$ in \cite[Theorem~5]{Meiburg2026} holds, \cref{thm:posslp,thm:intsign} give
\[
 \HGAS_2,\ \INTSIGN\in\mathsf{BPP}^{\PP}\cap\PTIME^{\NP^{\PP}}.
\]
The sign test in \cref{thm:intsign} uses exact rational arithmetic. The bound in \cref{prop:convergence} controls the iteration error. A floating-point implementation would also need a bound on rounding errors to certify the sign.
\end{remark}

\section{Variable degree: lower bounds and exact classification}\label{sec:hardness}

We first reduce signed square-root sum to $\HGAS_2$. A polynomial-time algorithm for $\HGAS_2$ would therefore settle a long-standing open problem. We then prove that $\HGAS_2$ is equivalent under polynomial-time many-one reductions to testing whether a rational linear combination of real algebraic numbers is negative.

\subsection{Square-root-sum lower bounds}\label{sec:ssr}

The lower bound rests on one integral: for every $a>0$,
\[
 \int_0^{2\pi}\frac{a\dd\theta}{a\cos^2\theta+\sin^2\theta}=2\pi\sqrt a .
\]
We build a rotating field whose ratio $R/\Omega$ is a rational combination of such integrands. Its rotation integral is then $2\pi$ times the given signed sum of square roots, so the origin is GAS exactly when the sum is negative.

\begin{proposition}\label[proposition]{prop:ssr}
$\SSR\redm\HGAS_2$. The reduction maps an instance with $m$ square roots to a planar homogeneous field of degree $2m+1$ with integer coefficients whose angular rate $\Omega$ is strictly positive on the unit circle.
\end{proposition}

\begin{proof}
Let $(b;c_1,\dots,c_m;a_1,\dots,a_m)$ be given and $E=b+\sum_jc_j\sqrt{a_j}$. Put $s=x^2+y^2$ and define the forms of degree $2m$
\begin{equation}\label{eq:PQ}
 Q=\prod_{j=1}^m\bigl(a_jx^2+y^2\bigr),\qquad P=bQ+s\sum_{j=1}^mc_ja_j\prod_{k\ne j}\bigl(a_kx^2+y^2\bigr),
\end{equation}
and the field
\begin{equation}\label{eq:ssrfield}
 f_1=xP-yQ,\qquad f_2=yP+xQ .
\end{equation}
Its degree is $2m+1$ and a direct expansion gives $H=xf_1+yf_2=sP$ and $K=xf_2-yf_1=sQ$. On the unit circle $R=P$ and $\Omega=Q>0$, so $Z=\varnothing$ and
\[
 \frac{R(\theta)}{\Omega(\theta)}=b+\sum_{j=1}^m\frac{c_ja_j}{a_j\cos^2\theta+\sin^2\theta}.
\]
For $a>0$, by symmetry and the substitution $t=\tan\theta$,
\[
 \int_0^{2\pi}\frac{a\dd\theta}{a\cos^2\theta+\sin^2\theta}=4\int_0^\infty\frac{a\dd t}{a+t^2}=2\pi\sqrt a .
\]
Hence $I=2\pi E$. By \cref{thm:criterion}\ref{crit:rotation}, the origin is GAS if and only if $E<0$. In particular, equality gives a non-GAS field.

The sum of the absolute values of the coefficients of $Q$ is $\prod_j(a_j+1)$, and that of $P$ is at most $(\abs b+2\sum_j\abs{c_j})\prod_j(a_j+1)$. Both bounds have polynomially many bits. Each $f_j$ has $2m+2$ dense coefficient positions, and the products in \eqref{eq:PQ} are expanded with polynomially many integer operations. The reduction runs in polynomial time.
\end{proof}

\begin{proposition}\label[proposition]{prop:ssrint}
$\SSR\redm\INTSIGN$.
\end{proposition}

\begin{proof}
Given $(b;c;a)$, let $D=(1+t^2)\prod_j(a_j+t^2)$ and
\[
 A=-\Bigl(b\prod_j(a_j+t^2)+(1+t^2)\sum_jc_ja_j\prod_{k\ne j}(a_k+t^2)\Bigr),
\]
so that $A/D=-\bigl(b/(1+t^2)+\sum_jc_ja_j/(a_j+t^2)\bigr)$, $\deg A\le\deg D-2$, and $D$ has no real roots. Since $\int_{\R}\dd t/(1+t^2)=\pi$ and $\int_{\R}a\dd t/(a+t^2)=\pi\sqrt a$, we get $\int_{\R}A/D\dd t=-\pi E$, which is positive if and only if $E<0$.
\end{proof}

\begin{example}[An algebraic threshold in a cubic family]\label[example]{ex:sqrt2}
With $m=1$, $a_1=2$, $c_1=1$ and $b=-k$ for rational $k$, \eqref{eq:PQ}--\eqref{eq:ssrfield} give $Q=2x^2+y^2$, $P=2(x^2+y^2)-k(2x^2+y^2)$, and $I=2\pi(\sqrt2-k)$. The origin is GAS exactly when $k>\sqrt2$. Thus $k=3/2$ gives a GAS field and $k=7/5$ gives a non-GAS field. \Cref{thm:fixed} decides this exact comparison in $\TC$.
\end{example}

\begin{remark}
\begin{enumerate}
\item \Cref{prop:ssr} leaves NP-hardness open, since $\SSR$ is not known to be NP-hard. The reduction uses degree $2m+1$, which grows with the instance, so it is consistent with \cref{thm:fixed}.
\item The square roots $\sqrt{a_j}$ arise from the quadratic factors $a_j+t^2$ in \cref{prop:ssrint}. For general rotating homogeneous fields with rational coefficients the normalised integral $I/\pi$ is algebraic and need not be expressible by radicals (\cref{ex:quintic}). In fact, $\HGAS_2$ is as hard as comparing sums of arbitrary real algebraic numbers (\cref{thm:exact}). Whether that problem is strictly harder than $\SSR$ is open (\cref{sec:discussion}).
\end{enumerate}
\end{remark}

\subsection{Exact classification: sums of real algebraic numbers}\label{sec:algsum}

A real algebraic number $\alpha$ is given in \emph{isolating-interval representation} by a polynomial $p\in\Z[t]$, densely encoded as in \cref{sec:prelim}, and rationals $u<v$ such that $p(u)p(v)\ne0$ and $\alpha$ is the only root of $p$ in $(u,v)$. A real root count checks validity in polynomial time \cite[Chapter~10]{BPR2006}.

Deciding the sign of an expression in real algebraic numbers is the basic predicate of exact geometric computation \cite{Yap1997}. The expressions treated there are more general than ours. They allow multiplication, division, radicals and roots of polynomials whose coefficients are themselves expressions, and their signs are decided by numerical approximation up to a separation bound \cite{BurnikelFleischerMehlhornSchirra2000,LiYap2001,BurnikelFunkeMehlhornSchirraSchmitt2009}. In complexity theory, Allender et al.\ proved that polynomial-time Blum--Shub--Smale machines with real algebraic constants decide, on binary inputs, exactly the problems in $\PTIME^{\PosSLP}$ \cite[Theorem~1.2]{ABKM2009}. There the algebraic numbers are fixed in advance, whereas here they are part of the input. The problem defined below is the simplest one of this kind: the sign of a single linear form in real roots of given polynomials. We give it a name because planar stability captures exactly this case (\cref{thm:exact}).

\begin{definition}[$\mathrm{ALGSUM}$]\label[definition]{def:algsum}
$\mathrm{ALGSUM}$ is the set of tuples $(b;c_1,\dots,c_r;\alpha_1,\dots,\alpha_r)$ with $r\ge0$, $b,c_j\in\Q$, and $\alpha_j$ real algebraic numbers in isolating-interval representation, such that $b+\sum_{j=1}^rc_j\alpha_j<0$.
\end{definition}

$\SSR$ is the restriction of $\mathrm{ALGSUM}$ to integer coefficients $b,c_j$ and numbers $\alpha_j=\sqrt{a_j}$, represented by the polynomial $t^2-a_j$ and the interval $(0,a_j+1)$.

The proof of the next theorem consists of four reductions. Two connect $\HGAS_2$ with $\INTSIGN$. The tangent substitution of \cref{lem:tangent} turns a rotation integral into an integral over the real line, and the field \eqref{eq:ssrfield} turns any such integral back into a rotation integral. The other two connect $\INTSIGN$ with $\ALGSUM$. A simple real root $\alpha$ of $p$ equals $1/(2\pi i)$ times the integral of $tp'(t)/p(t)$ around a small circle enclosing $\alpha$ and no other root, and a rational parametrisation of the circle turns this into an integral over the real line. Conversely, the residues of a rational function are the roots of a resultant \cite{Trager1976,LazardRioboo1990}, and its integral over the real line is $-2\pi$ times the sum of the imaginary parts of the residues in the upper half-plane.

\begin{theorem}[Exact classification at variable degree]\label{thm:exact}
The problems $\HGAS_2$, $\INTSIGN$ and $\mathrm{ALGSUM}$ are pairwise equivalent under polynomial-time many-one reductions. Consequently
\[
 \SSR\redm\mathrm{ALGSUM}\redm\PosSLP,
\]
the problem $\HGAS_2$ is equivalent to $\SSR$ if and only if $\mathrm{ALGSUM}\redm\SSR$, and it is equivalent to $\PosSLP$ if and only if $\PosSLP\redm\mathrm{ALGSUM}$.
\end{theorem}

\begin{proof}
We prove $\HGAS_2\redm\INTSIGN\redm\HGAS_2$ and $\mathrm{ALGSUM}\redm\INTSIGN\redm\mathrm{ALGSUM}$. The displayed chain then follows from the observation preceding the theorem and from \cref{thm:intsign}, and the last two statements are formal consequences.

\emph{$\HGAS_2\redm\INTSIGN$.} Run the algorithm of \cref{lem:preprocessing}. If it decides membership, output $(1,1+t^2)$ or $(-1,1+t^2)$ accordingly. Otherwise it outputs $A$, $D$ and $\sigma$ with $I=2\sigma\int_{\R}A/D\dd t$, and by \cref{thm:criterion}\ref{crit:rotation} the origin is GAS if and only if $(-\sigma A,D)\in\INTSIGN$.

\emph{$\INTSIGN\redm\HGAS_2$.} Let $(A,D)$ be given. If the side conditions fail, or if $D$ is constant, in which case $A=0$, output the field $(x,y)$, whose origin is not GAS. Otherwise $\delta=\deg D$ is even, $\delta\ge2$, and $\sigma=\sgn D(0)$ is the sign of $D$ on $\R$. Let $P$ and $Q$ be the forms of degree $\delta$ with
\[
 Q(1,t)=D(t),\qquad P(1,t)=-\sigma(1+t^2)A(t),
\]
which exist because $\deg A\le\delta-2$, and define $f$ by \eqref{eq:ssrfield}. As in the proof of \cref{prop:ssr}, $f$ has odd degree $\delta+1$ and integer coefficients, and $H=sP$, $K=sQ$ with $s=x^2+y^2$. The form $Q$ has no zero on the unit circle, because $D$ has no real root and $Q(0,1)$ is the leading coefficient of $D$. Hence $Z=\varnothing$, $\Omega$ has the sign $\sigma$, and the substitution $t=\tan\theta$ of \cref{lem:tangent} gives
\[
 I=\sigma\int_0^{2\pi}\frac{P(\cos\theta,\sin\theta)}{Q(\cos\theta,\sin\theta)}\dd\theta=2\sigma\int_{-\infty}^\infty\frac{P(1,t)}{Q(1,t)}\,\frac{\dd t}{1+t^2}=-2\int_{-\infty}^\infty\frac{A(t)}{D(t)}\dd t .
\]
By \cref{thm:criterion}\ref{crit:rotation}, the origin is GAS if and only if $(A,D)\in\INTSIGN$.

\emph{$\mathrm{ALGSUM}\redm\INTSIGN$.} Map invalid inputs to a fixed pair outside $\INTSIGN$. For a square-free $P\in\Z[t]$ of degree $N\ge2$ and bit size $\tau_P$ we have
\begin{equation}\label{eq:sepexplicit}
 \sep(P)>2^{-s(P)},\qquad s(P)=N\bigl(\lceil\tau_P\rceil+2\lceil\log_2(N+1)\rceil\bigr)\in\N,
\end{equation}
by \cref{lem:polyfacts}\ref{pf:landau} and~\ref{pf:mahler} and the computation in the proof of \cref{prop:convergence}, which uses only that the polynomial is square-free.

Replace each defining polynomial by its primitive square-free part. This part has polynomial bit size, because its Mahler measure is at most that of the original polynomial (\cref{lem:polyfacts}\ref{pf:factor}) and the coefficients of a polynomial of degree $n$ are bounded by $2^n$ times its Mahler measure.

Consider a summand $c\alpha$ with square-free polynomial $p=\sum_kp_kt^k$ of degree $n$ and interval $(u,v)$. The only root in $(u,v)$ is simple, so $p(u)p(v)<0$. For $n\ge2$, bisect the interval until $v-u\le2^{-s(p)}$, keeping the half on which $p$ changes sign. If a midpoint equals $\alpha$, add $c\alpha$ to $b$ and delete this summand, allowing the remaining sum to be empty. The number of steps is polynomial, and after $h$ bisections the endpoints share a denominator equal to $2^h$ times their initial common denominator.

For each remaining summand the closed disk with diameter $[u,v]$ contains no root of $p$ other than $\alpha$. This is immediate for $n=1$. For $n\ge2$, the diameter is less than $\sep(p)$ by \eqref{eq:sepexplicit}. We may omit bisection whenever we can verify this disk condition directly.

Let $\gamma=(u+v)/2$ and $\varrho=(v-u)/2$. The function $tp'(t)/p(t)$ has at most a simple pole at each root $\zeta$ of $p$, with residue $\zeta$, so the residue theorem gives
\[
 \alpha=\frac1{2\pi i}\oint_{\abs{t-\gamma}=\varrho}\frac{t\,p'(t)}{p(t)}\dd t .
\]
The map
\[
 s\mapsto t(s)=\gamma+\varrho\,\frac{s-i}{s+i}=\frac{vs+iu}{s+i},\qquad s\in\R,
\]
runs once counterclockwise through the circle minus the point $v$, and $t'(s)=2i\varrho/(s+i)^2$. Define the polynomials
\[
 \hat p(s)=(s+i)^np\bigl(t(s)\bigr)=\sum_{k=0}^np_k(vs+iu)^k(s+i)^{n-k},\qquad\hat q(s)=(s+i)^{n-1}p'\bigl(t(s)\bigr)
\]
in $\Q(i)[s]$. Then
\[
 \alpha=\frac\varrho\pi\int_{-\infty}^\infty\frac{N(s)}{M(s)}\dd s,\qquad N=(vs+iu)\,\hat q,\qquad M=(s+i)^2\,\hat p .
\]
The polynomial $M$ has no real root, because $p$ has no root on the circle. The coefficient of $s^n$ in $\hat p$ is $p(v)\ne0$, so $\deg M=n+2$, whereas $\deg N\le n$. Taking real parts gives
\[
 \alpha=\frac\varrho\pi\int_{-\infty}^\infty\frac{A_\alpha(s)}{D_\alpha(s)}\dd s,\qquad A_\alpha=\tfrac12\bigl(N\conj M+\conj NM\bigr),\qquad D_\alpha=M\conj M,
\]
where $A_\alpha,D_\alpha\in\Q[s]$, $D_\alpha$ is positive on $\R$, $\deg D_\alpha=2n+4$ and $\deg A_\alpha\le2n+2$. Summing and using $\int_{\R}\dd s/(1+s^2)=\pi$, we obtain
\[
 b+\sum_{j=1}^rc_j\alpha_j=\frac1\pi\int_{-\infty}^\infty\Bigl(\frac b{1+s^2}+\sum_{j=1}^rc_j\varrho_j\,\frac{A_{\alpha_j}(s)}{D_{\alpha_j}(s)}\Bigr)\dd s .
\]
Write the integrand as $A_0/D_0$ with $D_0=(1+s^2)\prod_jD_{\alpha_j}$. Let $c_A,c_D$ be the least common positive denominators of the coefficients of $A_0,D_0$, respectively. Then $A=c_A A_0$ and $D=c_D D_0$ are integer polynomials, $D$ has no real root and $\deg A\le\deg D-2$. Since $\int_{\R} A/D\dd s=\pi(c_A/c_D)E$ for $E=b+\sum_jc_j\alpha_j$, the output is $(-A,D)$.

To bound the bit cost, clear the endpoint denominators in each linear factor before taking powers, retaining the corresponding scalar denominators. The coefficient $\ell^1$-norm is submultiplicative. Thus each product of polynomially many such factors has polynomial bit size, as do the sums defining $\hat p,\hat q$. The same argument applies to $A_0,D_0$ and their common denominators. All degrees are polynomially bounded, so dense arithmetic takes polynomial time.

\emph{$\INTSIGN\redm\mathrm{ALGSUM}$.} Let $(A,D)$ be given. If the side conditions fail or $D$ is constant, output a fixed instance outside $\mathrm{ALGSUM}$. Otherwise apply \cref{lem:hermite} to obtain $A_1$ and a square-free $D_1$ of even degree $n\ge2$, with leading coefficient $\lambda_1$ and roots $\zeta_1,\dots,\zeta_n$, and let $\kappa_j=A_1(\zeta_j)/D_1'(\zeta_j)$ be the residue of $A/D$ at $\zeta_j$. By \cref{lem:residue},
\begin{equation}\label{eq:betasum}
 \int_{-\infty}^\infty\frac{A(t)}{D(t)}\dd t=-2\pi\sum_{\Ima\zeta_j>0}\beta_j,\qquad\beta_j=\Ima\kappa_j .
\end{equation}
Hence $(A,D)\in\INTSIGN$ if and only if $\sum_{\Ima\zeta_j>0}\beta_j<0$, and it suffices to compute isolating-interval representations of the real algebraic numbers $\beta_j$ with $\Ima\zeta_j>0$.

We use two resultants, writing $\rst_t$ for the resultant with respect to $t$. The Rothstein--Trager resultant \cite[Chapter~2]{Bronstein2005}
\[
 Q(w)=\rst_t\bigl(D_1(t),\,wD_1'(t)-A_1(t)\bigr)=\lambda_1^{n-1}\prod_{j=1}^n\bigl(wD_1'(\zeta_j)-A_1(\zeta_j)\bigr)\in\Z[w]
\]
has degree $n$ and roots $\kappa_1,\dots,\kappa_n$. Since $A_1$ and $D_1$ have real coefficients, the residue at $\conj{\zeta_j}$ is $\conj{\kappa_j}$, so the family $(\kappa_j)$ is closed under complex conjugation. Let $q_n$ be the leading coefficient of $Q$ and
\[
 R(y)=\rst_w\bigl(Q(w),\,Q(w-2iy)\bigr)=q_n^{2n}\prod_{j,l=1}^n\bigl(\kappa_j-\kappa_l-2iy\bigr).
\]
The polynomial $R$ has degree $n^2$ and leading coefficient $q_n^{2n}(-2i)^{n^2}\ne0$. Its roots are the numbers $(\kappa_j-\kappa_l)/(2i)$, and $\beta_j=(\kappa_j-\conj{\kappa_j})/(2i)$ is one of them. The coefficients of $R$ lie in $\Q(i)$. For real $y$, complex conjugation maps the product onto $\prod_{j,l}(\kappa_j-\kappa_l+2iy)=(-1)^{n^2}\prod_{j,l}(\kappa_l-\kappa_j-2iy)$, which is the same product because $n$ is even. Hence $R$ is real on $\R$, and therefore $R\in\Q[y]$. Both resultants are computed in polynomial time and have polynomial bit size \cite{BPR2006}.

Let $R^*\in\Z[y]$ be the primitive square-free part of $R$. Set $\eta=2^{-s(R^*)}$ as in \eqref{eq:sepexplicit} if $\deg R^*\ge2$, and $\eta=1$ otherwise. Distinct roots of $R^*$ are more than $\eta$ apart.

Let $\tau$ be the bit size of $D_1$ and take $\sigma_0$ from \eqref{eq:params}. The proof of \cref{prop:convergence} gives
\[
 \abs{\zeta_j}\le1+2^\tau,\qquad \abs{\Ima\zeta_j}\ge2^{-\sigma_0-1},\qquad
 \abs{D_1'(\zeta_j)}\ge\delta:=2^{-\sigma_0(n-1)} .
\]
By summing absolute monomial bounds on $\abs t\le2+2^\tau$, compute an integer $M\ge1$ of polynomial bit size bounding $\abs{A_1}$, $\abs{A_1'}$ and $\abs{D_1''}$ there. Compute $\tilde\zeta_j\in\Q(i)$ with $\abs{\tilde\zeta_j-\zeta_j}<\varepsilon$ for a dyadic $\varepsilon$ satisfying
\[
 0<\varepsilon<\min\bigl\{1,2^{-\sigma_0-2},\delta/(2M),\eta\delta^2/(16M^2)\bigr\}.
\]
This requires only polynomially many bits and takes polynomial time \cite{Pan2002}. The approximation stays in the same half-plane and satisfies $\abs{D_1'(\tilde\zeta_j)}\ge\delta/2$. Thus $\tilde\beta_j=\Ima\bigl(A_1(\tilde\zeta_j)/D_1'(\tilde\zeta_j)\bigr)$ is rational and
\[
 \abs{\tilde\beta_j-\beta_j}
 \le \frac{2M\varepsilon}{\delta}+\frac{2M^2\varepsilon}{\delta^2}
 \le \frac{4M^2\varepsilon}{\delta^2}<\frac{\eta}{4}.
\]
Hence $(\tilde\beta_j-\eta/2,\tilde\beta_j+\eta/2)$ isolates $\beta_j$ among the roots of $R^*$ and neither endpoint is a root. Output $(0;1,\dots,1;(\beta_j)_{\Ima\zeta_j>0})$ with these representations.
\end{proof}

\Cref{thm:exact} identifies the complexity of $\HGAS_2$ with that of $\mathrm{ALGSUM}$ under polynomial-time many-one reductions. Whether either reduction in $\SSR\redm\mathrm{ALGSUM}\redm\PosSLP$ can be reversed remains open (\cref{op:hardness}).

\begin{remark}[Scope of the classification]\label[remark]{rem:exact}
\begin{enumerate}
\item \Cref{thm:exact} replaces the square roots of \cref{prop:ssr} by arbitrary real algebraic numbers. Sums of real $k$th roots of integers (with $k$ fixed or given in unary) and sums of real roots of polynomials with non-solvable Galois group are instances of $\mathrm{ALGSUM}$. The comparison of the sum of the singular values of an integer matrix $M$ with a rational number reduces to $\mathrm{ALGSUM}$ by isolating the positive roots of $\det(t^2\mathrm{Id}-M^{\mathsf T}M)$ and taking their multiplicities as coefficients. All these problems therefore reduce to $\HGAS_2$.
\item Suppose that there is a polynomial $q$ such that every instance of $\mathrm{ALGSUM}$ of length $L$ with $E=b+\sum_jc_j\alpha_j\ne0$ satisfies $\abs E\ge2^{-q(L)}$. Then $\mathrm{ALGSUM}$ and $\HGAS_2$ are in $\PTIME$. Indeed, after replacing the defining polynomials by their square-free parts, bisection gives an approximation to $E$ with error strictly less than $2^{-q(L)-1}$ in polynomial time. Accept exactly when the approximation is below $-2^{-q(L)-1}$. Even for sums of square roots, the existence of such a uniform bound is open \cite{EisenbrandHaeberleSinger2023}. A proof that $\HGAS_2$ is $\PosSLP$-hard would refute the separation hypothesis for $\mathrm{ALGSUM}$ unless $\PosSLP\in\PTIME$.
\item Meiburg's preprint \cite[Theorem~18]{Meiburg2026} claims a reduction to $\PosSLP$ for the sign problem of arithmetic circuits with rational constants, exact division and nested real-root gates. Even without root gates this problem contains $\PosSLP$. Each root gate selects a distinct real root by its index in increasing order. The index is one plus the Sturm count of distinct real roots to the left of the isolating interval. Thus one layer of root gates on rational coefficients followed by a linear form suffices for $\mathrm{ALGSUM}$. Our reduction to $\PosSLP$ via \cref{thm:intsign} is independent of the preprint.
\end{enumerate}
\end{remark}

\begin{corollary}[What a matching classification would imply]\label[corollary]{cor:barrier}
Let $\mathcal C$ be a class of languages that is closed under polynomial-time many-one reductions.
\begin{enumerate}
\item\label{bar:upper} If $\HGAS_2\in\mathcal C$, then $\mathrm{ALGSUM}\in\mathcal C$ and $\SSR\in\mathcal C$. In particular, $\HGAS_2\in\PTIME$ would give $\SSR\in\PTIME$, and $\HGAS_2\in\NP$ would give $\SSR\in\NP$.
\item\label{bar:lower} If every language in $\mathcal C$ is polynomial-time Turing reducible to $\HGAS_2$ and the separation hypothesis of \cref{rem:exact} holds, then $\mathcal C\subseteq\PTIME$.
\end{enumerate}
Consequently, a proof that $\HGAS_2$ is complete for a class $\mathcal C$ would place $\SSR$ in $\mathcal C$, and, if $\mathcal C\not\subseteq\PTIME$, it would refute the separation hypothesis.
\end{corollary}

\begin{proof}
\ref{bar:upper} follows from \cref{thm:exact}, because $\SSR$ is a restriction of $\mathrm{ALGSUM}$. For \ref{bar:lower}, the separation hypothesis gives $\HGAS_2\in\PTIME$ by \cref{rem:exact}, and a language that is polynomial-time Turing reducible to a language in $\PTIME$ is in $\PTIME$.
\end{proof}

By \cref{cor:barrier}, hardness of $\HGAS_2$ for a class $\mathcal C\not\subseteq\PTIME$ under polynomial-time Turing reductions would imply that for every polynomial $q$ some $\mathrm{ALGSUM}$ instance of length $L$ satisfies $0<\abs E<2^{-q(L)}$. We know of no such family.

\begin{example}[A threshold that is not a radical]\label[example]{ex:quintic}
Let $\alpha\approx-1.1673$ be the real root of $p=t^5-t+1$. Modulo $3$ the polynomial $p$ is irreducible (it is coprime to $t^9-t$), and modulo $2$ it factors as $(t^2+t+1)(t^3+t^2+1)$. By the Frobenius cycle criterion its Galois group contains a $5$-cycle and a permutation of type $(2,3)$, whose cube is a transposition. The conjugates of this transposition under the $5$-cycle connect all five letters, so the group is $S_5$. Thus $\alpha$ is not expressible by radicals.

On $(-13/10,-1)$ we have $p'>0$ and
\[
 p(-6/5)=-901/3125<0<41/7776=p(-7/6).
\]
Thus the interval isolates $\alpha$ and $-6/5<\alpha<-7/6$. On the closed disk $\abs{z+23/20}\le3/20$ with diameter $[-13/10,-1]$ we have $\abs{\arg(-z)}\le\arctan(3/20)<\pi/12$ and $\abs z\ge1$. Hence $\Rea p'(z)=5\Rea(z^4)-1>0$ throughout the disk. Integration along line segments shows that $p$ is injective there, so we may use the interval without bisection.

For the instance $(7/6;1;\alpha)$ the construction in \cref{thm:exact} gives $c_A=12\cdot10^{10}$, $c_D=10^{10}$ and $\deg D=16$. The field for $(-A,D)$ has degree $17$ and maximum absolute coefficient $2\,145\,195\,028\,000$ ($41$ bits). Its rotation integral is $2\pi(c_A/c_D)(\alpha+7/6)=24\pi(\alpha+7/6)<0$, so its origin is GAS. Here $\alpha+7/6\approx-6.4\cdot10^{-4}$. With $6/5$ in place of $7/6$ the origin is not GAS, since $\alpha+6/5>0$.
\end{example}

\section{Extension to quasi-homogeneous fields}\label{sec:quasi}

In a quasi-homogeneous field the variables scale differently: the field keeps its form under $x\mapsto\lambda^px$, $y\mapsto\lambda^qy$ for coprime positive integer weights $p,q$. Rays from the origin are replaced by the curves $\{(r^pu,r^qv):r>0\}$, and the unit circle by the curve $u^{2q}+v^{2p}=1$. With these replacements the polar criterion of \cref{sec:criterion} holds unchanged (\cref{thm:quasicriterion}).

The new feature is the parity of the weights. If one weight is even, every rotating field is symmetric under a reflection combined with time reversal, so the origin is a centre and never GAS (\cref{prop:evenweight}). If both weights are odd, the substitution $X=x^q$, $Y=y^p$ turns the field into a homogeneous one and divides the rotation integral by $pq$ (\cref{prop:oddweights}). The two facts reduce quasi-homogeneous GAS to the homogeneous case in polynomial time, even when the weights are part of the input (\cref{thm:quasicomplexity}).

Tang and Zhang \cite{TangZhang2019} studied changes of variables from quasi-homogeneous to homogeneous systems. Gavrilov, He and Xiao \cite[Theorems~2.5 and~2.8]{GavrilovHeXiao2026} described the corresponding pullback of foliations and the role of the parity of the weights in the centre problem. For GAS we must also track the direction of motion and the change in radius over one turn. Weighted homogeneity is also a standard tool in nonlinear control, where it serves to construct Lyapunov functions and stabilizing feedback laws \cite{Kawski1989,Rosier1992,BacciottiRosier2005,BhatBernstein2005}.

\subsection{Quasi-polar coordinates}

Let $p,q$ be coprime positive integers and $\delta\ge0$ an integer. A polynomial has \emph{weight $k$} if each of its monomials $x^ay^b$ satisfies $pa+qb=k$. The field $F=(P,Q)$ is \emph{quasi-homogeneous of type $(p,q)$ and degree $\delta$} if $P$ has weight $p+\delta$ and $Q$ has weight $q+\delta$. For every $\lambda>0$,
\[
 F(\lambda^px,\lambda^qy)=(\lambda^{p+\delta}P(x,y),\lambda^{q+\delta}Q(x,y)).
\]
Thus if $(x(t),y(t))$ solves $\dot z=F(z)$, so does $(\lambda^px(\lambda^\delta t),\lambda^qy(\lambda^\delta t))$. Local and global attraction therefore coincide. The homogeneous case corresponds to $p=q=1$ and $\delta=d-1$. We use \cref{def:gas} unchanged.

Let $S=\{(u,v):u^{2q}+v^{2p}=1\}$ and let $E=(px,qy)$ be the Euler field. Every $z\ne0$ has a unique representation $z=(r^pu,r^qv)$ with $(u,v)\in S$ and $r=(x^{2q}+y^{2p})^{1/(2pq)}>0$. The field $X_S(u,v)=(-2pv^{2p-1},2qu^{2q-1})$ is tangent to the smooth closed curve $S$ and does not vanish there. Denote its solution through $(1,0)$ by $(u(\theta),v(\theta))$ and its least period by $T$. Define
\begin{equation}\label{eq:NKquasi}
 N=qx^{2q-1}P+py^{2p-1}Q,\qquad K=pxQ-qyP,
\end{equation}
and
\begin{equation}\label{eq:ROmegaquasi}
 R(\theta)=\frac{N(u(\theta),v(\theta))}{pq},\qquad \Omega(\theta)=\frac{K(u(\theta),v(\theta))}{2pq}.
\end{equation}
$N$ has weight $2pq+\delta$ and $K$ has weight $p+q+\delta$. For $p=q=1$, $N=H$ and $K$ is the polynomial $K$ of \eqref{eq:HK}.

\begin{lemma}[Quasi-polar form]\label[lemma]{lem:quasipolar}
In the coordinates $(r,\theta)$, the equation $\dot z=F(z)$ becomes $\dot r=r^{\delta+1}R(\theta)$, $\dot\theta=r^\delta\Omega(\theta)$.
\end{lemma}

\begin{proof}
Let $\Phi(r,\theta)=(r^pu(\theta),r^qv(\theta))$ and $H=x^{2q}+y^{2p}$. Then $\partial_r\Phi=E(\Phi)/r$, and $X_S(\Phi)=(-2pr^{q(2p-1)}v^{2p-1},2qr^{p(2q-1)}u^{2q-1})=r^{2pq-p-q}\partial_\theta\Phi$. Since $E\wedge X_S=2pqH\ne0$ off the origin, write $F=aE+bX_S$. Taking wedge products, $E\wedge F=b\,E\wedge X_S$ and $F\wedge X_S=a\,E\wedge X_S$, so $b=K/(2pqH)$ and $a=N/(pqH)$. At $\Phi(r,\theta)$ we have $H=r^{2pq}$, $N=r^{2pq+\delta}N(u,v)$ and $K=r^{p+q+\delta}K(u,v)$. Comparing $\dot r\,\partial_r\Phi+\dot\theta\,\partial_\theta\Phi=F=ar\,\partial_r\Phi+br^{2pq-p-q}\partial_\theta\Phi$ gives $\dot r=ar=r^{\delta+1}N(u,v)/(pq)$ and $\dot\theta=br^{2pq-p-q}=r^\delta K(u,v)/(2pq)$.
\end{proof}

Let $Z=\{\theta\in\R/T\Z:\Omega(\theta)=0\}$. We identify each angle with the corresponding point of $S$. If $K\not\equiv0$, then $K$ cannot vanish identically on $S$ by the scaling identity for $K$. Hence $Z$ is finite by analyticity and compactness. We call $F$ \emph{rotating} if $Z=\varnothing$.

\begin{theorem}[Quasi-homogeneous criterion]\label{thm:quasicriterion}
Let $F$ be quasi-homogeneous of type $(p,q)$ and degree $\delta\ge0$ with real coefficients. If $Z\ne\varnothing$, the origin is GAS if and only if $R<0$ on $Z$. If $Z=\varnothing$, the origin is GAS if and only if $I=\int_0^TR(\theta)/\abs{\Omega(\theta)}\dd\theta<0$.
\end{theorem}

\begin{proof}
By \cref{lem:quasipolar}, the time change $\dd\tau/\dd t=r^\delta$ gives \eqref{eq:angulartime} on a circle of length $T$. Thus the estimates and the necessity arguments in \cref{sec:criterion} apply with $d=\delta+1$ and $2\pi$ replaced by $T$. In particular, $R<0$ on a nonempty $Z$ or $I<0$ in the rotating case gives $r(\tau)\le e^{C-c\tau}r(0)$ with $c>0$. This ensures forward completeness since $\dd t/\dd\tau=r^{-\delta}$ and $\delta\ge0$. It gives Lyapunov stability and attraction in the Euclidean norm because $r(z)$ is continuous at zero and $\abs{x}\le r^p$, $\abs{y}\le r^q$.
\end{proof}

\subsection{Structure of quasi-homogeneous polynomials}

\begin{lemma}\label[lemma]{lem:residues}
For every integer $k$ there is a unique pair $(a_0,b_0)$ with $0\le a_0<q$, $0\le b_0<p$ and $pa_0+qb_0\equiv k\pmod{pq}$. Every quasi-homogeneous polynomial $g$ of weight $k$ has the form $g=x^{a_0}y^{b_0}g^\circ(x^q,y^p)$, where $g^\circ$ is a homogeneous polynomial of degree $(k-pa_0-qb_0)/(pq)$ in two variables, or zero.
\end{lemma}

\begin{proof}
Reducing the congruence modulo $q$ gives $pa_0\equiv k\pmod q$, and reducing it modulo $p$ gives $qb_0\equiv k\pmod p$. Since $p,q$ are coprime, these conditions are equivalent to the original congruence and determine $a_0,b_0$ uniquely in the indicated ranges. For each monomial of weight $k$ we then have $a=a_0+qa'$ and $b=b_0+pb'$ for nonnegative integers $a',b'$, with $pq(a'+b')=k-pa_0-qb_0$.
\end{proof}

Applied to $K$ and $N$, the lemma gives
\begin{equation}\label{eq:KNcirc}
 K=x^{c_0}y^{d_0}K^\circ(x^q,y^p),\qquad N=x^{e_0}y^{f_0}N^\circ(x^q,y^p).
\end{equation}
The map $\Psi(u,v)=(u^q,v^p)$ sends $S$ into the unit circle since $(u^q)^2+(v^p)^2=1$. Its image is the whole circle if $p$ and $q$ are odd, the closed half-circle $\{X\ge0\}$ if $q$ is even, and $\{Y\ge0\}$ if $p$ is even.

\begin{lemma}[Rotating case]\label[lemma]{lem:quasirotating}
Suppose $Z=\varnothing$. Then $p+q+\delta\equiv0\pmod{pq}$, the number $n=(p+q+\delta)/(pq)$ is even, and
\begin{equation}\label{eq:rotatingform}
 P=y^{p-1}\tilde P(x^q,y^p),\qquad Q=x^{q-1}\tilde Q(x^q,y^p),
\end{equation}
with $\tilde P,\tilde Q$ homogeneous of degree $n-1$. Moreover $K=K^\circ(x^q,y^p)$ and $N=x^{q-1}y^{p-1}N^\circ(x^q,y^p)$ with
\begin{equation}\label{eq:KNtilde}
 K^\circ=pX\tilde Q-qY\tilde P,\qquad N^\circ=qX\tilde P+pY\tilde Q,
\end{equation}
and $K^\circ$ has no zero on $\Psi(S)$.
\end{lemma}

\begin{proof}
Since $K$ does not vanish on the axes away from zero, \eqref{eq:KNcirc} forces $c_0=d_0=0$, giving $p+q+\delta\equiv0\pmod{pq}$. The weights of $P$ and $Q$ are therefore congruent to $-q$ and $-p$ modulo $pq$, respectively. The corresponding pairs in \cref{lem:residues} are $(0,p-1)$ and $(q-1,0)$. Both residual forms have degree $n-1$, which proves \eqref{eq:rotatingform}. Substitution into \eqref{eq:NKquasi} gives \eqref{eq:KNtilde}. Since $K=K^\circ\circ\Psi$, the form $K^\circ$ is nonzero on the connected set $\Psi(S)$, which contains an antipodal pair in each case. A homogeneous form of odd degree would take opposite signs there. Thus $n$ is even.
\end{proof}

\subsection{The rotating case}

\begin{proposition}[An even weight forces a centre]\label[proposition]{prop:evenweight}
Suppose $Z=\varnothing$. If $q$ is even, then $(x,y,t)\mapsto(-x,y,-t)$ preserves the system. If $p$ is even, then $(x,y,t)\mapsto(x,-y,-t)$ preserves it. In either case every nonzero orbit is periodic, so the origin is a centre and is not GAS.
\end{proposition}

\begin{proof}
Let $q$ be even. By \eqref{eq:rotatingform}, $P$ is even and $Q$ is odd in $x$. Thus $\sigma(x,y)=(-x,y)$ satisfies $F\circ\sigma=-\sigma F$, so $\sigma z(-t)$ is a solution whenever $z(t)$ is. Since $\abs{\Omega}$ is bounded below by a positive constant, every nonzero orbit crosses the axis $x=0$ twice in one turn. Each crossing occurs in finite physical time because $r$ stays positive and finite on bounded intervals of angular time. Shift time so that two successive crossings occur at $0$ and $t_1>0$. Reflect the segment $[0,t_1]$ about $t_1$ by setting $z(t_1+s)=\sigma z(t_1-s)$ for $0\le s\le t_1$. Uniqueness gives a solution returning to $z(0)$ at $2t_1$, which extends periodically. The argument for even $p$ uses the axis $y=0$.
\end{proof}

\begin{proposition}[Odd weights reduce to the homogeneous case]\label[proposition]{prop:oddweights}
Suppose $Z=\varnothing$ and $p,q$ are odd. Let $G=(q\tilde P,p\tilde Q)$, a homogeneous field of odd degree $n-1$ in the variables $(X,Y)$. Then $G$ is rotating in the sense of \cref{thm:criterion}\ref{crit:rotation}, with $H_G=N^\circ$ and $K_G=K^\circ$, and
\begin{equation}\label{eq:IFIG}
 I_F=\frac{I_G}{pq}.
\end{equation}
Consequently $F$ is GAS if and only if $G$ is GAS.
\end{proposition}

\begin{proof}
From \eqref{eq:KNtilde}, $XG_1+YG_2=N^\circ$ and $XG_2-YG_1=K^\circ$, and $K^\circ$ does not vanish on the circle because $\Psi(S)$ is the whole circle. For \eqref{eq:IFIG}, let $(X,Y)=\Psi(u(\theta),v(\theta))=(\cos\varphi,\sin\varphi)$. Differentiating along $X_S$,
\begin{align*}
 \frac{\dd\varphi}{\dd\theta}&=X\frac{\dd Y}{\dd\theta}-Y\frac{\dd X}{\dd\theta}
 =u^q\cdot2pq\,v^{p-1}u^{2q-1}+v^p\cdot2pq\,u^{q-1}v^{2p-1}\\
 &=2pq\,u^{q-1}v^{p-1}\bigl(u^{2q}+v^{2p}\bigr)=2pq\,u^{q-1}v^{p-1},
\end{align*}
which is nonnegative and is strictly positive off the axes. Since odd powers are bijective on $\R$, $\Psi$ maps $S$ homeomorphically onto the circle. Thus $\varphi$ increases by $2\pi$ as $\theta$ ranges from $0$ to $T$. By \eqref{eq:ROmegaquasi} and \cref{lem:quasirotating},
\[
 \frac{R(\theta)}{\abs{\Omega(\theta)}}
 = 2u^{q-1}v^{p-1}\frac{N^\circ(X,Y)}{\abs{K^\circ(X,Y)}}
 = \frac{1}{pq}\frac{N^\circ(\cos\varphi,\sin\varphi)}{\abs{K^\circ(\cos\varphi,\sin\varphi)}}\,\frac{\dd\varphi}{\dd\theta}.
\]
This identity holds also at the axes. Integrating over one turn gives \eqref{eq:IFIG}, and \cref{thm:quasicriterion,thm:criterion} give the equivalence.
\end{proof}

The same transformation describes the change of time. Under the hypotheses of \cref{prop:oddweights},
\[
 \mathrm D\Psi(x,y)F(x,y)=x^{q-1}y^{p-1}G(\Psi(x,y)).
\]
The factor is positive off the axes. Each nonzero trajectory crosses the axes at isolated times, so the induced change of time is strictly increasing.

\subsection{The non-rotating case}

We encode $p,q,\delta$ in binary. For each of $P,Q$ we list the rational coefficients in order of increasing exponent of $x$, including a zero for every missing monomial of the prescribed weight. Write $L$ for the bit length of this input. The exponents in $P,Q$ may be exponential in $L$. The decomposition \eqref{eq:KNcirc} lets us test the signs on $Z$ using polynomials of degree $O(L)$.

\begin{lemma}[Testing the angular equilibria]\label[lemma]{lem:quasinonrotating}
One can decide whether $Z$ is empty and whether $R<0$ on $Z$ by the following tests.
\begin{enumerate}
\item\label{nr:axes} For $\eta\in\{1,-1\}$, the point $(0,\eta)$ belongs to $Z$ exactly when $P(0,\eta)=0$, and there $R=\eta Q(0,\eta)/q$. Likewise $(\eta,0)$ belongs to $Z$ exactly when $Q(\eta,0)=0$, and there $R=\eta P(\eta,0)/p$.
\item\label{nr:roots} Suppose $K\not\equiv0$. The points of $Z$ off the axes are the preimages under $\Psi$ of
\[
 \varepsilon(1,t)/\sqrt{1+t^2},\qquad
 t\in\R\setminus\{0\},\quad K^\circ(1,t)=0,\quad \varepsilon\in\{1,-1\}.
\]
Require $\varepsilon=1$ if $q$ is even and $\varepsilon\sgn t=1$ if $p$ is even. For $N\not\equiv0$, the sign of $R$ at each preimage $(u,v)$ is the sign of
\[
 (\sgn u)^{e_0}(\sgn v)^{f_0}\varepsilon^{m}N^\circ(1,t),\qquad m=\deg N^\circ.
\]
If $N\equiv0$ then $R$ vanishes everywhere.
\item\label{nr:identically} If $K\equiv0$, then $Z$ is all of $S$, and $R<0$ on $S$ if and only if $e_0=f_0=0$ and $N^\circ<0$ on $\Psi(S)$.
\end{enumerate}
The tests run in time polynomial in $L$.
\end{lemma}

\begin{proof}
At $(0,\eta)$, \eqref{eq:NKquasi} gives $K=-q\eta P$ and $N=p\eta Q$. At $(\eta,0)$ it gives $K=p\eta Q$ and $N=q\eta P$. This proves \ref{nr:axes}. Off the axes, \eqref{eq:KNcirc} gives $K(u,v)=0$ exactly when $K^\circ(\Psi(u,v))=0$. Writing $\Psi(u,v)=\varepsilon X_0(1,t)$, where $X_0=(1+t^2)^{-1/2}$, gives the listed roots and parity constraints. For $N\not\equiv0$, homogeneity gives $N^\circ(\Psi(u,v))=X_0^m\varepsilon^mN^\circ(1,t)$, proving \ref{nr:roots}. Finally, if $K\equiv0$ then $Z=S$. Strict negativity of $N$ on both axes forces $e_0=f_0=0$ in \eqref{eq:KNcirc}. In this case $N=N^\circ\circ\Psi$, proving \ref{nr:identically}.

For the running time, let $D_k=(k-pa_0-qb_0)/(pq)$ with $a_0,b_0$ as in \cref{lem:residues}. The extended Euclidean algorithm computes the residues in polynomial time. There are exactly $\max\{0,D_k+1\}$ monomials of weight $k$, and $D_k>k/(pq)-2$. Thus the number of coefficient positions for $P$ alone gives $\delta/(pq)<L+1$. It follows that
\[
 \deg K^\circ\le\frac{p+q+\delta}{pq},\qquad
 \deg N^\circ\le\frac{2pq+\delta}{pq}
\]
for the nonzero forms, so both degrees are $O(L)$. We form their coefficient lists by shifting the binary exponents as in \eqref{eq:NKquasi}, applying \cref{lem:residues} and combining coefficients. All these operations have polynomial bit cost. For each image point off the axes we enumerate the sign pairs of its preimages, determined by the coordinate signs and the parities of $p,q$. The axis tests and univariate sign determination of \cref{lem:preprocessing} therefore suffice. For \ref{nr:identically} one uses the same parametrisation of the circle or half-circle, testing every admissible $t$ and the axis points separately.
\end{proof}

\subsection{Complexity}

Write $\mathrm{QHGAS}_2$ for the GAS problem with the encoding above and $\mathrm{QHGAS}(p,q,\delta)$ for its restriction to a fixed type and degree.

\begin{theorem}\label{thm:quasicomplexity}
The following statements hold.
\begin{enumerate}
\item\label{qc:fixed} For every fixed $(p,q,\delta)$, $\mathrm{QHGAS}(p,q,\delta)\in\TC$. If $p,q$ are odd and $n=(p+q+\delta)/(pq)$ is an even integer, the problem is $\TC$-complete under $\AC$ Turing reductions.
\item\label{qc:uniform} $\mathrm{QHGAS}_2$ is equivalent to $\HGAS_2$ under polynomial-time many-one reductions. In particular $\mathrm{QHGAS}_2\redm\PosSLP$, $\mathrm{QHGAS}_2\in\ETR\cap\coETR$, and $\mathrm{QHGAS}_2$ is equivalent to $\mathrm{ALGSUM}$.
\item\label{qc:hard} For each fixed type $(p,q)$ with both weights odd, the problem with $\delta$ as part of the input is equivalent to $\mathrm{ALGSUM}$ under polynomial-time many-one reductions. In particular, $\SSR$ reduces to this restriction. The restriction to inputs with one even weight lies in $\PTIME$ even when $p,q,\delta$ vary.
\end{enumerate}
\end{theorem}

\begin{proof}
Combine \cref{thm:quasicriterion}, \cref{lem:quasirotating}, \cref{prop:evenweight,prop:oddweights} and \cref{lem:quasinonrotating} into the following procedure. Decide whether $Z=\varnothing$ by \cref{lem:quasinonrotating}. If $Z\ne\varnothing$, decide $R<0$ on $Z$ by the same lemma. If $Z=\varnothing$ and $p$ or $q$ is even, reject. If $Z=\varnothing$ and $p,q$ are odd, form $G=(q\tilde P,p\tilde Q)$ by relabelling exponents and decide whether $G$ is GAS.

For \ref{qc:fixed}, the conditions $Z\ne\varnothing$ and $R<0$ on $Z$ are first-order conditions over $\Q$ on the coefficients by \eqref{eq:NKquasi} and the equation of $S$. The last branch uses the semialgebraic criterion of \cref{prop:semialgebraic} for the fixed-degree field $G$, whose coefficients depend linearly on the input. Quantifier elimination and the circuit argument of \cref{thm:fixed} give the stated upper bound.

For the matching lower bound, suppose $p,q$ are odd and $n$ is an even integer. Then $n\ge2$. Map the empty word to the all-zero word, which has invalid denominators. For a nonempty input use the degree-$(n-1)$ hard instance $G$ of \cref{thm:fixedcomplete} in variables $X,Y$. Construct $F$ by \eqref{eq:rotatingform} with $\tilde P=G_1/q$ and $\tilde Q=G_2/p$. The weights are $q(p-1)+pq(n-1)=p+\delta$ and $p(q-1)+pq(n-1)=q+\delta$. Widen each magnitude block by $p+q$ bits to accommodate the fixed denominators. Each numerator bit is copied or set to a constant, so the construction preserves the projection.

The polynomial $K_G$ has values $1$ and $-b$ at $(1,0)$ and $(0,1)$, respectively, with $b>0$ by \cref{lem:sidon}. It has zeros but none on the axes. Direct substitution gives $K=K_G\circ\Psi$ and $N=x^{q-1}y^{p-1}(H_G\circ\Psi)$, irrespective of rotation. The map $\Psi$ is a bijection from $S$ to the circle. At every zero of $K$ the prefactor in $N$ is strictly positive. Thus the invariant-ray tests in \cref{thm:quasicriterion,thm:criterion} have the same answer. This proves the claimed hardness.

For \ref{qc:uniform}, the preliminary tests run in polynomial time by \cref{lem:quasinonrotating}. In each branch that decides the answer, output $(-x,-y)$ for yes and $(x,y)$ for no. In the remaining branch output $G$. Its degree $n-1$ is $O(L)$ by the same degree bound, and its coefficients have polynomial bit size. This gives $\mathrm{QHGAS}_2\redm\HGAS_2$. Conversely, a homogeneous field of degree $d$ has type $(1,1)$ and $\delta=d-1$. Reversing the coefficient list of each component gives $\HGAS_2\redm\mathrm{QHGAS}_2$. The other claims follow from \cref{thm:posslp,prop:etr,thm:exact}.

For \ref{qc:hard}, the preliminary tests already decide the answer when one weight is even. Suppose both weights are odd and fixed. The upper bound follows from \ref{qc:uniform}. The reduction from $\mathrm{ALGSUM}$ through $\INTSIGN$ in \cref{thm:exact} produces a rotating homogeneous field $G$ of odd degree $n-1$ on every valid input. For an invalid input use the rotating non-GAS field $G=(-Y,X)$. In either case define $F$ by \eqref{eq:rotatingform} with $\tilde P=G_1/q$ and $\tilde Q=G_2/p$. Then $\delta=pqn-p-q\ge0$ since $n\ge2$. Each component has $n$ coefficient positions by \cref{lem:residues}, so we obtain the required encoding in polynomial time. Since $K^\circ=K_G$ has no zero on the circle, \cref{prop:oddweights} applies and preserves the GAS decision. The conclusion for $\SSR$ follows from \cref{thm:exact}.
\end{proof}

\begin{example}\label[example]{ex:nilpotentfamily}
Consider $\dot x=-y+ax^2$, $\dot y=x^3+bxy$ with $a,b\in\Q$, of type $(1,2)$ and degree $\delta=1$. Since
\[
 K=x^4+(b-2a)x^2y+2y^2,
\]
the field rotates exactly when $(b-2a)^2<8$. Then the origin is a centre by \cref{prop:evenweight}, in agreement with Llibre and Pessoa \cite[Theorem~2(b)]{LlibrePessoa2009}. The case $(a,b)=(1,0)$ is the counterexample of Rahimabadi and Taghirad \cite{RahimabadiTaghirad2017} to the additional condition $2a+b=0$ in \cite[Theorem~11(2)]{AlgabaFuentesGarcia2012}.

The even weight is essential here. The field $\dot x=y$, $\dot y=-x^5-x^2y$ also has a nonzero nilpotent linear part. Its weights are $(1,3)$ and $\delta=2$. Its angular polynomial $K=-x^6-x^3y-3y^2$ is strictly negative off the origin. The field $G=(3Y,-X-Y)$ in \cref{prop:oddweights} has trace $-1$ and determinant $3$, so the origin is GAS.
\end{example}

\begin{example}\label[example]{ex:LFpullback}
Take type $(3,1)$ and let $G$ be the Liu--Fitzsimmons cubic of \cref{ex:LF}. Then \eqref{eq:rotatingform} gives a field of ordinary degree eleven,
\[
 \dot x=y^2\bigl(4x^3-x^2y^3-6xy^6-y^9\bigr),\qquad
 \dot y=\tfrac13\bigl(x^3+4x^2y^3+xy^6-6y^9\bigr),
\]
with $\delta=8$ and zero linear part. By \cref{prop:oddweights}, $I_F=I_G/3=-2\pi/3$ and the origin is GAS.
\end{example}

\section{Lyapunov stability and the equality case}\label{sec:hls}

Lyapunov stability differs from GAS in two places. For rotating fields the tests are $I\le0$ and $I<0$, so they differ exactly at a centre, where $I=0$. We first show that centres can be recognized in polynomial time (\cref{cor:centre}). For fields with invariant rays, a ray of equilibria rules out attraction but is compatible with Lyapunov stability, so the test along the rays changes (\cref{thm:hls}).

A bounded forward solution of a polynomial differential equation extends for
all positive time, so the stability condition in \cref{def:gas} implies
forward completeness for sufficiently small initial states.

\subsection{Testing for a centre}

\begin{lemma}[Testing equality]\label[lemma]{lem:zero}
Given valid $\ALGSUM$ data, one can decide in polynomial time whether
$E=b+\sum_j c_j\alpha_j$ vanishes.
\end{lemma}

\begin{proof}
Let $p_j$ be the defining polynomials. Take the monic square-free part $P$
of $(t-1)\prod_j p_j(t)$ over $\Q$. Its degree and coefficient bit sizes are
polynomial in the input length by the product bound for coefficient norms
and the factor bound used in \cref{thm:exact}. Combot's algorithm
\cite[Theorem~1]{Combot2026} computes in polynomial time a basis over
$\Q$ for the linear relations among the labelled complex roots of $P$.
We match the labels to disjoint isolating disks by approximating
the roots of the primitive integer multiple of $P$ to less than a quarter
of the separation bound in \eqref{eq:sepexplicit}. Degree one requires no matching.
We identify each specified root by real root isolation
and exact comparison with the interval endpoints. In particular, if the
interval contains roots of several factors, we select the unique root
of $p_j$ there, using the gcd with $p_j$.
Give the root $1$ weight $b$, add $c_j$ to the weight of $\alpha_j$
for each $j$, and use zero for all other contributions. This includes
coincident roots and rational summands. The resulting rational vector
lies in the computed relation space exactly when $E=0$. Rational linear
algebra decides this membership in polynomial time.
\end{proof}

\begin{corollary}\label[corollary]{cor:centre}
For dense rational planar homogeneous fields, deciding whether the origin
is a centre takes polynomial time, even when the degree is part of the input.
\end{corollary}

\begin{proof}
A centre has no invariant ray. Test this by the first steps of
\cref{lem:preprocessing}, rejecting even degrees and all fields with
$Z\ne\varnothing$. Otherwise the return multiplier is $e^I$, so the origin
is a centre exactly when $I=0$ \cite[Theorem~20.2]{Korda2026supp}.
Use the residue construction in \cref{thm:exact}, equation~\eqref{eq:betasum},
and apply \cref{lem:zero} to the sum of the $\beta_j$.
\end{proof}

\subsection{The complexity of Lyapunov stability}

\begin{theorem}\label{thm:hls}
For every fixed $d\ge1$, $\HLS(2,d)$ is complete for DLOGTIME-uniform
$\TC$ under $\AC$ Turing reductions. With the degree in the input,
$\HLS_2$ and $\ALGSUM$ are polynomial-time many-one equivalent.
\end{theorem}

\begin{proof}
\emph{Upper bounds.}
When $Z\ne\varnothing$, Korda's criterion
\cite[Theorem~19.1 and Remarks~19.3 and~21.1]{Korda2026supp} is
\[
 \exists c\ge0\quad\forall (x,y)\in\R^2\quad
 x^2+y^2=1\ \Longrightarrow\ H(x,y)\le c\abs{K(x,y)} .
\]
This includes $K\equiv0$. It is semialgebraic over $\Q$ for fixed degree,
and decidable in polynomial time at variable degree by quantifier elimination
in a fixed number of variables \cite[Theorem~14.14]{BPR2006}.
For $Z=\varnothing$ the test is $I\le0$
\cite[Theorem~20.2]{Korda2026supp}. The certificate in \cref{prop:semialgebraic}
with the weak sign condition gives semialgebraicity on this branch too.
The argument of \cref{thm:fixed} therefore gives the fixed-degree upper bound.
At variable degree, $Z$ is always nonempty for even $d$. For odd $d$,
test whether $Z$ is empty by checking $B\equiv0$, the real roots of
$B$ and the vertical direction, as in \cref{lem:preprocessing}.
If $Z\ne\varnothing$, output
a fixed yes or no instance of $\ALGSUM$ according to Korda's test.
In the rotating case, output a fixed yes instance for a centre, detected by
\cref{cor:centre}. Otherwise $I\le0$ is equivalent to $I<0$, and we apply
\cref{thm:exact} to the original field.

\emph{Variable-degree lower bound.}
Reject invalid data by outputting $(x,y)$. If $E=0$, as tested by
\cref{lem:zero}, also output $(x,y)$, since the question is $E<0$.
Otherwise the construction through $\INTSIGN$ in \cref{thm:exact} produces
a rotating field with $I$ a positive multiple of $E$. Its origin is
Lyapunov stable exactly when $E<0$.

\emph{Fixed-degree lower bound.}
We give one construction for both parities. For the empty word take
$u=0$, $v=1$, so $D=v-u^2=1$. For $n\ge1$ use $a,e,b,k,L,\sigma_i$
from \cref{lem:sidon} with $t=\lceil n/2\rceil$ and
$k=\max\{2,\lceil\log_2(n+1)\rceil\}$, which preserves the proof.
All exponents in $a$ are positive, and the low block of $b$ consists of ones. Thus $a$ is even and $b$ is odd. With $m=2kL+2$, put
\[
 u=2^m a+e,\qquad v=2^{2m}a^2+2^{m+1}b+e^2,\qquad
 D=v-u^2=2^{m+1}(b-ae)\ne0 .
\]
The map $w\mapsto(u,v)$ is in uniform $\AC$. Indeed $e<2^{kL}$ and
$b<2^{2kL}$, so the displayed blocks are disjoint. The potential nonzero
bits of $a^2$ are $w_i$ at $2k\sigma_i$ and $w_i\wedge w_j$ at
$k(\sigma_i+\sigma_j)+1$ for $i<j$. The Sidon property and $k\ge2$
make all these positions distinct. The same construction gives the
constant bits of $e^2$ with $\sigma_i$ replaced by $L-\sigma_i$.
Since $a<2^{2kL}$, each magnitude fits in $8kL+4$ bits. We can pad to
$2^{4k+6}$ bits, a polynomial width since $n<2^k\le4n$. The position
tests are first-order definable as in \cref{lem:sidon}.

Consider the degree-$d$ field
\[
 \dot x=y^{d-1}(ux-vy),\qquad \dot y=y^{d-1}(x-uy).
\]
Writing $z=x-uy$ gives $\dot z=-Dy^d$ and $\dot y=y^{d-1}z$.
If $D>0$, the positive definite form $z^2+Dy^2$ is constant along
solutions, so the origin is stable. If $D<0$, the ray
$(x,y)=s(u+\sqrt{-D},1)$, $s>0$, carries the equation
$\dot s=\sqrt{-D}\,s^d$. Arbitrarily small initial states on it
leave a fixed neighbourhood. Thus stability holds exactly when $D>0$.
For nonempty words this means $ae<b$. In both cases the test accepts
the complement of $\mathrm{MAJORITY}$. One output negation
implements a majority gate, proving the stated hardness.
\end{proof}

\begin{remark}[Isolation at even degree]\label[remark]{rem:nonisolated}
For $d>1$ the field in the last construction vanishes on $y=0$.
At even degree every Lyapunov-stable instance has a line of equilibria.
Indeed, by the argument of \cref{cor:even}, some unit vector $w$ satisfies
$K(w)=K(-w)=0$ and $H(-w)=-H(w)$. If either radial rate were positive,
arbitrarily small initial conditions on the corresponding ray would leave
a fixed neighbourhood of the origin. Stability therefore forces $H(w)=0$.
Since $H(w)$ and $K(w)$ are the radial and tangential components of the
field at $w$, we get $f(w)=0$. Homogeneity gives $f(sw)=0$ for every
real $s$. In particular, an isolated equilibrium at the origin cannot
be Lyapunov stable at even degree.
\end{remark}

\begin{corollary}[Centres at fixed degree]\label[corollary]{cor:fixedcentre}
For every fixed odd $d\ge1$, deciding whether the origin is a centre
is complete for DLOGTIME-uniform $\TC$ under uniform $\AC$ Turing reductions.
For even $d$ no such centre exists.
\end{corollary}

\begin{proof}
A centre requires $Z=\varnothing$, which excludes even degrees. For odd
$d$, retain the rotating certificate of \cref{prop:semialgebraic}, including
$\lambda\ne0$ and $b_j>0$, and replace its final inequality by
$\Ima w_{m-1}=0$. The resulting formula expresses $Z=\varnothing$ and
$I=0$. The fixed-degree argument of \cref{thm:fixed} gives membership in $\TC$.

For hardness take the linear field $f=(ux-vy,x-uy)$ from the proof of
\cref{thm:hls}. The construction ensures $D=v-u^2\ne0$. If $D<0$, the
expanding ray rules out a centre. If $D>0$, in coordinates $(x-uy,\sqrt D\,y)$
the system is a rotation with angular speed $\sqrt D$. Hence the origin is
a centre exactly when $D>0$. This tests the complement of $\mathrm{MAJORITY}$.

For odd $d\ge3$, multiply $f$ by $x^{d-1}+y^{d-1}$. This factor is
positive off the origin and bounded away from zero on each orbit ellipse,
so the periodic orbits for $D>0$ remain periodic. The invariant ray for
$D<0$ persists. As in \cref{thm:fixedcomplete}, the four monomials in each
component are distinct, so producing the new coefficient list requires
only copying entries and inserting zeros. One output negation completes
the reduction.
\end{proof}

\section{Discussion and open problems}\label{sec:discussion}

\Cref{tab:summary} separates two ways in which a planar stability problem
can grow. At fixed degree, only the bit lengths of the coefficients
increase. When the degree varies, the number of algebraic summands in
the rotation integral can also grow.

\begin{table}[!ht]
\centering\small
\renewcommand{\arraystretch}{1.28}
\begin{tabular}{@{}lccc@{}}
\toprule
Homogeneous problem & Fixed odd $d$ & Fixed even $d$ & Variable $d$ \\
\midrule
Global asymptotic stability & $\TC$-complete & Empty & $\eqvm\ALGSUM$ \\
Lyapunov stability & $\TC$-complete & $\TC$-complete & $\eqvm\ALGSUM$ \\
Centre recognition & $\TC$-complete & Empty & In $\PTIME$ \\
\bottomrule
\end{tabular}
\caption{Planar homogeneous fields with dense rational coefficients
(\cref{thm:fixedcomplete,thm:exact,cor:centre,thm:hls,cor:fixedcentre}).
Completeness uses uniform $\AC$ Turing reductions. Equivalence uses
polynomial-time many-one reductions.}\label{tab:summary}
\end{table}

At fixed degree a single product comparison already encodes a majority
vote. At even degree every Lyapunov-stable instance has a line of equilibria
(\cref{rem:nonisolated}). Allowing non-isolated equilibria is therefore
essential to the even-degree hardness result.

For quasi-homogeneous fields the weights also matter
(\cref{thm:quasicomplexity}). At fixed type and degree, GAS is in $\TC$.
It is $\TC$-complete if $p,q$ are odd and $(p+q+\delta)/(pq)$ is an even
integer. At variable degree each fixed pair of odd weights retains the
full complexity of $\ALGSUM$, whereas one even weight suffices for a
polynomial-time test.

\subsection{Which part of the problem remains open?}

For dense input, \eqref{eq:main-equivalence} gives
\begin{equation}\label{eq:polynomial-time}
 \HGAS_2\in\PTIME
 \iff \HLS_2\in\PTIME
 \iff \INTSIGN\in\PTIME
 \iff \ALGSUM\in\PTIME .
\end{equation}
The outstanding polynomial-time question can therefore be stated entirely
in terms of arithmetic. Invariant rays can be handled in polynomial
time, even when the field vanishes on a ray. In the rotating case we
can also detect a centre in polynomial time. The remaining task is
to decide whether a nonzero rotation integral is positive or negative.
Conversely, the construction of \cref{thm:exact} encodes any algebraic
sum in a rotating field. Even a decision algorithm restricted to
rotating fields with nonzero integral would suffice, since
\cref{lem:zero} handles equality before the reduction.

For example, a bound $|E|\ge 2^{-q(L)}$ for every nonzero sum
\eqref{eq:algsum-intro} of input length $L$, with a single polynomial
$q$, would suffice for all four polynomial-time algorithms. It would
let us decide the sign by approximating the individual roots to
polynomially many bits (\cref{rem:exact}). An exact symbolic algorithm
could instead decide the sign without proving such a separation bound.

The unconditional upper bounds also transfer. For each problem $X$ in
\eqref{eq:main-equivalence}, \cref{cor:CH,prop:etr} give
\[
 X\in\PTIME^{\PP^{\PP^{\PP}}}\subseteq\CH,\qquad
 X\in\ETR\cap\coETR .
\]
Indeed, these classes are closed under polynomial-time many-one
reductions. The first inclusion uses the direct reduction to $\PosSLP$
and the published bound \eqref{eq:posslpCH}. It is independent of the
stronger preprint bounds discussed in \cref{rem:upper}.

\subsection{Arithmetic comparisons and weaker reductions}

\begin{problem}\label[problem]{op:hardness}
Does $\ALGSUM\redm\SSR$ hold? Does $\PosSLP\redm\ALGSUM$ hold?
\end{problem}

Either reduction would identify both stability problems with a familiar
arithmetic problem. A reduction to $\SSR$ would make a polynomial-time
algorithm for signed square-root sum sufficient for planar stability.
The known reduction from $\SSR$ only transfers algorithms in the other
direction. A reduction from $\PosSLP$ would make the two stability
problems equivalent to positivity testing for integer arithmetic circuits.
By \cref{cor:barrier} it would also rule out the separation bound above
unless $\PosSLP\in\PTIME$. The two reductions could both hold. Even
then, their common membership in $\PTIME$ would be a separate question.

\begin{problem}\label[problem]{op:tc0}
Is $\HGAS_2$ hard for DLOGTIME-uniform $\mathsf{NC}^1$ under
DLOGTIME-uniform $\AC$ Turing reductions?
\end{problem}

Here $\mathsf{NC}^1$ uses logarithmic depth and bounded fan-in.
A polynomial-time reduction can itself perform any computation in
$\mathsf{NC}^1$. Consequently the equivalences in \eqref{eq:main-equivalence}
do not settle this question under the weaker reductions.

\subsection{Limits of the planar classification}

Our representation lists all coefficients. A sparse homogeneous
polynomial with exponents in binary can have degree exponential in
its input length. In that setting the degree bounds used in
\cref{lem:preprocessing} no longer give polynomial bit complexity.

\begin{problem}\label[problem]{op:dim3}
Is $\HGAS(3,3)$ decidable?
\end{problem}

This is the first open dimension for homogeneous cubic fields
\cite[Section~11.3]{ShevchenkoLiuLiu2026}. In the plane, angular motion
between invariant rays is monotone, and in the absence of invariant rays
a single revolution determines the radial multiplier. In dimension three
the angular flow is on the sphere, and the same dichotomy no longer applies.

\paragraph{Formal verification.}
We used Lean~4.30.0 with Mathlib to check the stability and
centre criteria, the fixed-degree circuit bounds and the polynomial-time
reductions in \eqref{eq:main-equivalence}. The formalization includes the
sign algorithm and its error bounds, the counting hierarchy bound in
\cref{cor:CH} and the quasi-homogeneous classification in
\cref{thm:quasicomplexity}. It measures time on binary stack machines
and checks uniformity through logarithmic-time direct connections.
Some proofs use different algorithms. For example, the equality test in
\cref{lem:zero} is verified using pairwise field traces. The theorem
map gives the precise statements, encodings and proof dependencies.
The Lean sources and theorem map are available at
\url{https://github.com/j49liu/planar_hgas_lean}
(\href{https://github.com/j49liu/planar_hgas_lean/tree/93d683e220a660d0a7107273c6101e703d1bad33}{commit~\texttt{93d683e}}).

\paragraph{Use of AI.}
Claude Code assisted in developing the fixed-degree and variable-degree
reductions for GAS and in drafting the manuscript. OpenAI Codex assisted
with the literature review, proof checks and revisions, and developed
the arguments for Lyapunov stability and fixed-degree centre recognition.
Codex developed the Lean formalization, adapting the author's existing
Lean proof for the cubic Lyapunov obstruction in \cref{ex:LF}.

\bibliographystyle{abbrv}
\bibliography{refs}
\end{document}